\documentclass[11pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,left=.87in,right=.87in,top=.93in,bottom=.92in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{13,70,88}
\definecolor{link}{RGB}{7,83,105}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdfauthor={David Ganz},pdftitle={The Geometry of Computational Universes: A Representation and Classification Theory for Embedded Computation},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\allowdisplaybreaks
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{ink}The Geometry of Computational Universes\par}
\smallskip
{\large A Representation and Classification Theory\\
for Embedded Computation\par}
\medskip
David Ganz
\end{center}
\begin{abstract}
Three Boolean responses suffice for NEXP-complete truth and parsimonious $\#\mathsf{EXP}$-complete counting in dependency quantified Boolean formulas with a CNF matrix. The responses see the three pairs of disjoint, equally long address blocks. This resolves the CNF cases with three, four and five existential variables asked by Cheng et al. We classify every hereditary family of coordinate observations with a circuit verifier by five tests for exponential nondeterministic computation, two further tests for polynomial space, and bounded quantifier prefixes otherwise. The same tests work for linear observations over every fixed finite field. We then determine how resources change the computation available inside a problem. One integral pairing gives minimum machine dimensions over the integers, rationals and all residue rings. On computable communication graphs the open components determine four regimes ending in analytic completeness. We characterize when entire families admit a uniform classifier and realize every monotone finite diagram of the observation classes by prime tests on one integer coordinate.
\end{abstract}

\section{Introduction}

Give one player a string $x$ and a second player a string $y$.
Each must return one bit. They agree on their strategies before
the strings are chosen. A verifier sees both strings and both
answers. It can insist that equal strings receive equal answers.
The players have then specified a single table. With addresses
of length $n$, that table has $2^n$ entries, although the
verifier reads only two of them on any one trial.

What could those two bits accomplish? Let the strings name
configurations of a machine. Require a one on the start
configuration and a zero on rejecting configurations. Whenever
$y$ is a successor of $x$, require a one at $x$ to imply a one
at $y$. A table satisfying these tests certifies that the
machine never reaches rejection. For a halting deterministic
machine this certifies acceptance. The table can contain a run
far longer than the description of the verification problem.

Now give a third player both strings. If that player sees the
whole input, its answer can be eliminated by trying both values
at the verifier. Instead add a single selector bit $k$, seen by
the first player but hidden from the third. At zero require the
third answer to equal the first. At one, the third player must
still supply the answer from zero. The verifier now has two bits
at one address and a third bit at another. Two bits can choose
a literal of a three-literal clause, while the third bit reads
a proposed truth assignment. This permits a succinct formula
with exponentially many clauses to be checked.

These examples motivate the question of the paper. Given a
precise description of the operations, observations and rules
of composition available inside a problem, which computations
can be performed there? We call such a description a
\emph{computational universe}. Its geometry consists of the
inclusions and intersections of observations, the order of
permitted resources, and the ways partial experiments can be
joined. The word geometry here entails no metric. It matters,
for instance, whether two players can carry the same answer
through a change of input, and whether a collection of local
tables can be assembled into a single strategy.

\subsection{The finite classification}

For three equally long addresses the following is the first
main application:
\[
 \forall X,Y,Z\qquad
 \Phi\big(X,Y,Z,A(X,Y),B(Y,Z),C(Z,X)\big).
\]
Choose the three Boolean functions before the universal test.
Even if $\Phi$ is an explicit conjunction of clauses,
the existence problem is $\mathsf{NEXP}$-complete. The number
of solutions can be exactly the number of accepting computations
of an arbitrary nondeterministic exponential-time machine.
No private indices and no other response functions occur in
the final instance. Clause width is unrestricted.

Cheng et al.~\cite[Theorem~23 and Section~6]{vCheng} established
NEXP-completeness for six responses in CNF and asked for the
exact complexity with three, four or five responses.
Theorem~\ref{v:triangle} answers these questions. The verifier
restriction matters. A circuit can compare addresses and then
condition another test on the result. In a CNF verifier one
cannot simply introduce a new existential variable for every
gate when the number of responses is the parameter under study.
Our proof first enforces comparisons with fragments of the
other two tables and then identifies all copies of each logical
entry. It also determines the values on unused addresses. This
last point is essential to the counting statement.

For general circuit verifiers, Theorem~\ref{v:spectrum} treats
every nonempty family closed under deleting players and input
coordinates, up to relabeling. It asks whether specified patterns
occur at \emph{every size}. A single large example does not
suffice. If none of five exponential tests survives, an algorithm
recursively removes one small table or reduces a pair of
potentially huge tables to an implicit system of binary clauses.
If two more patterns are excluded, a bounded quantifier prefix
suffices. The polarity of its first block may be part of the
input. The result is then a tagged choice of problems. Theorem
\ref{l:linear} keeps the tests unchanged for linear measurements,
provided all restrictions to subspaces are allowed.

\subsection{A guide to the other classifications}

The following are four ways to change the question asked of a
system. Each has its own invariant. They are connected by
explicit constructions later in the paper.

\paragraph{Allow a message to carry a natural number.}
A bit wire has a compact space of possible messages. A wire
carrying an arbitrary natural number, called open below, need
not. With computably enumerated local prohibitions the difference
can change even the logical form of a solution. Theorem
\ref{l:four} gives the exhaustive list
\[
 \Pi^0_1,\qquad \Sigma^0_2,\qquad \Pi^0_3,\qquad \Sigma^1_1 .
\]
Here the last class is lightface analytic. The transition from
the third to the fourth depends on whether one connected
component of open wires is infinite. Counting the wires cannot
detect it. Theorem~\ref{l:budget} realizes all allowed changes of
these four answers on one fixed tree of maximum degree three.

\paragraph{Require one implementation across restrictions.}
A state may be redundant in one experiment and indispensable
in another. With private tests and shared operations a list of
locally minimized machines need not fit the same state budget.
Section~\ref{m:shared} gives an exact compatibility condition
and complexity classifications. For integral multilinear
machines the answer is numerical. Pair the integer span of
reachable states with the span of observations made by all
surrounding experiments. The Smith factors $h_i$ of this
pairing give, among other quantities,
\[
 \begin{array}{ll}
 \text{least free dimension modulo }m&
             \#\{i:m\nmid h_i\},\\[2pt]
 \text{least state count with addition modulo }m&
             \displaystyle\prod_i m/\gcd(m,h_i).
 \end{array}
\]
The second minimum allows arbitrary deterministic state
encodings. Theorem~\ref{m:inverse} solves the reverse problem
of prescribing the dimensions across resource sets and rings.

\paragraph{Remove an operation or a query.}
An inventory is a set of available resources. The minimal
inventories supporting a computation describe exactly which
deletions destroy it. The exhaustive binary example in
Section~\ref{a:bool} takes account of duplication in the
implementation of a gate. In Section~\ref{p:peer} the available
operation is a query about another input. On a constructed
language complete for polynomial space under parallel parity
reductions, $b-1$ queries permit error-free prediction almost
everywhere. With $b-2$ queries, the absolute difference between
correct and incorrect predictions is eventually bounded by a
prescribed slowly growing function for observers under the
specified space and advice bounds. One may choose $b$ growing.
This is a resource-sensitive prediction theorem.

\paragraph{Ask whether the diagram is recoverable.}
Theorem~\ref{a:schedule} gives an exact criterion for recovering
operations generated by stacks under schedules with unused slots.
Theorem~\ref{a:game} converts that criterion into one about
membership in polynomial time, using the known deterministic
time hierarchy. In Section~\ref{a:meta} the problem becomes
classification of whole families. For a complete base test at
arithmetical level $n$, testing for one classifier on a given
resource box costs two more levels. Computing all minimal
failures costs three. Theorem~\ref{a:regions} and
Corollary~\ref{a:avoid} identify exactly when arbitrary upward
failure diagrams of the correct logical complexity can occur,
even on overlapping regions.

\subsection{What joins the results}

For a fixed model there are three separate mathematical tasks.
First find an internal implementation that remains legal under
composition. Then prove an upper bound on all legal instances
at the proposed boundary. Finally ask whether the information
used in those proofs can itself be extracted from the given
description. A positive answer to the first task alone gives
a lower reduction. The second can require a wholly different
argument. The third can be undecidable even when the alternatives
are two classes known to be different.

A concrete synthesis appears in Theorem~\ref{a:prime}. Take
any finite set of resources. Label each inventory by a finite
prefix answer, the polynomial-space answer, or the exponential
nondeterministic answer, respecting the order specified there.
A machine with just one integer coordinate can select exactly
that diagram by modular observations. The same construction
works over all fixed finite fields for the linear view problem.
The rule connecting a modular observation to an allowed family
of questions is explicit. Corollary~\ref{a:combined} replaces
the machine's available preparations by the outputs of costed
programs. Corollary~\ref{a:real} applies the general classification
of classifiers to actual game languages.

\subsection{Prior work and conventions}

Incomplete information and games provide classical sources of
high complexity \cite{aGames}. For earlier structural restrictions
on dependency quantified Boolean formulas see in particular
Scholl et al.~\cite{aScholl}. The bounded-response comparison
in Sections~\ref{v:start} and~\ref{v:cnf} uses the distinctions
between verifier syntax and observation patterns in
\cite{vCheng,vFung}. The implicit binary-clause step uses the
implication criterion of \cite{aTwo} and a recursive reachability
calculation as in \cite{aSav}. We include the arguments to make
the space bound for nested calls explicit. The automata sections
use the classical distinction between equivalent states and
compatible partial observations \cite{mTATA,mGupta} and the
linear realization theory of multiplicity tree automata
\cite{mKMW}. Further comparisons are made at the relevant
theorems. We do not rely on a priority assumption.

All finite inputs use explicit descriptions unless a succinct
convention is specified. Write $\mathsf{NEXP}$ for nondeterministic
time $2^{n^{O(1)}}$ and $\mathsf{EXPTIME}$ for its deterministic
counterpart. Standard machine characterizations are as in
\cite{aAB,mCKS}. Superscript $\mathsf P$ denotes polynomial
hierarchy levels, superscript $0$ the arithmetical hierarchy
and superscript $1$ the analytical hierarchy. A computable
enumeration may run forever. A structural classification names
the case detected by the stated test. Coincidence of named
complexity classes is never ruled out merely by assigning them
different cases.

\clearpage
\begingroup
\small
\tableofcontents
\endgroup

\subsection*{How to read the classification statements}
\noindent
\begin{tabular}{@{}p{.25\linewidth}p{.33\linewidth}p{.34\linewidth}@{}}
\toprule
Result & What stays fixed & What the input supplies\\
\midrule
\ref{v:spectrum}, \ref{l:linear} & A hereditary family & Views and a verifier\\[3pt]
\ref{v:triangle} & Three pairwise views in the indicated pattern &
Addresses of varying length and clauses\\[3pt]
\ref{l:four} & A typed graph &
A program listing forbidden tuples\\[3pt]
\ref{m:spectrum} & The experiment rules &
An integral library and permissions\\[3pt]
\ref{a:game} & A schedule and a device &
A game with annotated gates\\[3pt]
\ref{a:regions} & A base predicate and regions &
A presentation of a problem family\\
\bottomrule
\end{tabular}

\clearpage

\section{Information available to a finite computation}\label{v:start}

Suppose a verifier asks several questions about a hidden input.
Each question receives one bit. Before the input is chosen, a player
specifies how to answer each question from the part of the input visible
there. The player wins if the verifier accepts on every input. What
changes when one observation is removed? For instance, two independent
addresses can test closure under a transition. Three independent
addresses can test a clause of a succinct formula. But a third
response seeing both addresses can be powerless if it has no additional
role. We determine precisely which patterns suffice in a hereditary
family. Later we will also restrict the verifier itself to clauses.

\subsection{Promise and templates}

Let $U$ be the finite set of universal bits. The response rows are
indexed by $i$ and have views $D_i\subseteq U$. A solution consists of
functions $f_i:\{0,1\}^{D_i}\to\{0,1\}$ with
\[
 \forall u\in\{0,1\}^U\qquad
 C\big(u,(f_i(u|_{D_i}))_i\big)=1 ,
\]
where $C$ is an explicit Boolean circuit. The truth problem asks whether
a solution exists. This is dependency quantified Boolean formula
truth with a circuit matrix. To avoid ambiguity we call the zero-one
array with entries $[j\in D_i]$ the \emph{view matrix}. Both its
dimensions are explicit, even when one is zero. Every row gives a
separate response. A response may ignore some of its arguments.
Having permission to read a view once does not give permission to
introduce a second response on it.

A family $\mathcal H$ of view matrices is hereditary if it is nonempty
and closed under independent row and column permutations and deletions.
We study inputs promised to have their view matrix in $\mathcal H$.
In particular algorithms need not decide membership. We use polynomial
time many-one reductions preserving the promise. Membership of a
promise problem in a class means that an algorithm of the specified
complexity is correct on promised inputs. Bounds depending on the
fixed family can be built into this algorithm.

\begin{definition}[Observation tests]\label{v:templates}
A template is a sequence of matrices indexed by positive integers
$n$. It occurs if every size belongs to $\mathcal H$. For the
following lists, $X,Y,Z$ are disjoint groups of $n$ columns each,
$k$ is one further column and juxtaposition denotes union. Each entry
in parentheses is one row, and only displayed columns are present.
Consider first the five templates
\begin{equation}\label{v:five}
 \begin{gathered}
 (X,Y,Z),\qquad (X,X,Y),\qquad
 (Xk,Y,XY),\qquad (Xk,Yk,XY),\\
 ([i\ne j])_{1\le i,j\le n}.
 \end{gathered}
\end{equation}
The next two are
\begin{equation}\label{v:two}
 (X,Y),\qquad ([j\le i])_{1\le i,j\le n}.
\end{equation}
We call the latter square pattern the staircase.
For an alternating word $w$ in $\forall,\exists$, make a block of
$n$ columns for each universal letter and $n$ rows for each
existential letter. Each row sees exactly the columns preceding it.
Call $w$ available if this prefix template occurs. The empty word
is always available.
\end{definition}

All these tests are monotone in size by deletion. For a word $w$
let $Q_w$ denote quantified circuit truth with that block pattern
and arbitrary explicit block sizes. A tagged union of such problems
has instances $(w,I)$ asking the question $Q_w$ on $I$. The tag
is supplied with the input. In particular such a union need not
have the complexity of taking a conjunction of answers from two
different levels or polarities.

\begin{theorem}[Hereditary classification]\label{v:spectrum}
Apply the following tests in order.
\begin{enumerate}
\item If one of \eqref{v:five} occurs, truth is
$\mathsf{NEXP}$-complete.
\item Otherwise, if either of \eqref{v:two} occurs, truth is
$\mathsf{PSPACE}$-complete.
\item Otherwise the available words have bounded length. Truth
is polynomial time equivalent to the tagged union of $Q_w$ for
the longest available words. Length zero gives polynomial time.
At positive length $l$, a single starting polarity gives completeness
for $\Sigma_l^{\mathsf P}$ or $\Pi_l^{\mathsf P}$ according as
the first letter is existential or universal. Both polarities
give the tagged union of these complete problems.
\end{enumerate}
\end{theorem}

These are unconditional completeness statements. A claim that the
structural cases always give distinct complexity classes would
require further separation results. The lower tests occur inside
the family itself. Thus a lower proof survives passage to any
subfamily retaining its template. An upper proof by exclusion
survives any further hereditary restriction. This is the sense in
which the tests describe a whole collection of restrictions at once.

The number of responses alone is insufficient for this classification.
Cheng et al.~\cite[Theorem~4]{vCheng} already give the two- and
three-response disjoint-address results with a disjunctive normal
form verifier. The proof below includes the circuit cases to
locate the role of the addresses. The structural issue is to
obtain matching upper bounds with arbitrary overlapping inputs,
including instances with many successive two-response stages.

\subsection{Lower bounds on the templates}

For any instance, guessing all entries of all response tables and
checking the circuit on all universal assignments takes nondeterministic
exponential time. In a fixed order of guesses with deterministic
verification there is also one accepting computation per solution.

For $(X,Y)$ take a deterministic polynomial-space decider. Use
addresses coding configurations with the input fixed. Invalid codes
may be left unconstrained except for consistency. The verifier
requires agreement of the two responses at equal addresses. Their
common table marks configurations. Require that the initial
configuration is marked, every rejecting configuration is unmarked
and the marked set is closed under successor. The last test reads
the first address as the source and the second as the target.
All conditions are circuits of polynomial size since the local
transition on a full configuration has that complexity. If the
machine accepts, mark just the reachable configurations. On a
rejecting run closure forces a forbidden mark. This proves the
space lower bound with just two response bits.

An arbitrary quantified Boolean circuit embeds in the staircase.
Use the alternating prefix $\forall u_1\exists a_1\cdots
\forall u_n\exists a_n$, inserting unused variables as necessary
while preserving order. Existential strategies are functions of
preceding universal values, because previous existential choices
are already determined by those values. This prefix realizes
exactly the staircase. For completeness, polynomial-space
reachability also reduces directly to quantified circuits.
Allow self-loops and choose a common accepting configuration
by deterministic cleanup. For endpoints $p,r$ the test for a path
of length at most $2^j$ guesses a midpoint $m$, universally chooses
one of the pairs $(p,m),(m,r)$, and tests that pair with exponent
$j-1$. At zero check equality or a step. Using a selector circuit
per level shares the single recursive call. The required $j$ is
bounded by the configuration bit length. Unrolling therefore takes
polynomial size. Similarly the fixed-block completeness used below
is the quantified predicate characterization of the polynomial
hierarchy, with the polynomial-time predicate unrolled as a circuit.

For the exponential lower tests we spell out a common source.
A succinct formula has $n$-bit clause and variable indices. A
circuit returns three signed variable indices per clause.
Satisfiability of such a list is $\mathsf{NEXP}$-hard. We record
the construction also for the later counting argument.

\begin{lemma}[Addressing a computation]\label{v:tableau}
For a fixed nondeterministic exponential-time machine and an input,
one can construct in polynomial time a circuit-view instance with
as many solutions as accepting paths. One can also construct a
succinct three-literal formula satisfiable exactly on acceptance.
\end{lemma}

\begin{proof}
Use a one-tape simulation with deterministic work between choices.
A fixed number of tapes may be simulated by consecutive scans of
encoded tape tracks, taking at most a polynomial in the original
time. Preserve the indices of distinct choices even if their
actions coincide. On acceptance return deterministically to the
left end and idle there, and use a distinct absorbing rejection
state. Choose a power of two $T$ with polynomially many index
bits strictly exceeding the time through cleanup by at least two
and large enough to contain all visited cells and the input.
Use a tableau of $T$ rows and $T$ positions. A label encodes a
symbol and optionally a head with its state and legal outgoing
choice. Use exactly one code per label and no unused bits for
choices at a nonhead cell.

The initial row checks the input, blanks and the unique initial
head, with any legal initial choice. The terminal row requires the
accepting head at the left end. A local rule reads a cell and
its two neighbors and determines the new center symbol and the
presence and state of a new head there. It leaves the new head's
choice free among legal choices. At the ends substitute exterior
markers and forbid outward moves. Starting at the initial row,
induction gives exactly one head per row and a legal path. In
particular the choice stored at the unique head controls all
affected cells of the next row. The terminal state idles uniquely.
Every accepting path gives one tableau and the choice indices
recover it uniquely.

For the circuit version take four independent universal addresses
with time and position fields. Supply at each address a vector
of responses seeing just this address, one per label bit. Check
legal codes and agreement of the vectors whenever addresses
coincide. Check the initial and terminal requirements and test
the local rule whenever the four addresses name a neighborhood
and its next center. At an end use the in-bounds addresses and
ignore the spare address. All address conditions are binary
comparisons, successor tests and checks against input positions.
Universal testing imposes every local rule. Agreement forces a
single table everywhere, giving the claimed bijection.

For the succinct formula put variables on the label bits of every
cell. Forbid each illegal local assignment by a clause, including
initial and boundary conditions. The number of bits in such a
constraint is constant. A long clause can be replaced by a chain
of partial OR gates, encoding each gate by its constant list of
clauses of length at most three and asserting the output.
Repeat a literal to pad shorter clauses. Time, position, template
number and a constant local index identify clauses and auxiliary
variables. A circuit decodes these fields, computes adjacent
indices, and tests which initial symbol applies using comparisons
against the explicit input positions. Pad unused clause indices
by tautologies and choose a common index length for variables and
clauses. Unused variable codes do not affect satisfiability.
We use only the circuit version for the path count.
\end{proof}

For $(X,Y,Z)$ put a variable index and an additional clause index
in each address. Require the three outputs to agree whenever
their variable indices agree, pairwise and irrespective of the
additional fields. Comparing two settings of one table with the
same entry of a second table forces independence of the additional
field. Decode a clause from the first address and test its signed
disjunction when the three variable indices are those in the
clause. Every clause can be tested this way and a satisfying
assignment supplies all three tables.

For $(X,X,Y)$ two bits at the clause index $x$ select a literal
of the clause, with the fourth selector code forbidden. At variable
index $y$ a single bit supplies the assignment. Whenever $y$ is
the selected index, require the selected literal to be true.
Write this verifier as $T(x,y,a_0,a_1,b)$. For $(Xk,Y,XY)$
and $(Xk,Yk,XY)$ the first response now gives $a_0$ at $k=0$
and $a_1$ at $k=1$. Require the third response to equal the
first at zero. At one apply $T$ using the third, first and second
bits in that order. The third response cannot see $k$ and so
supplies the saved value $a_0$. The second response at one is
a function of $y$ alone. In the reverse direction a literal
selection and assignment furnish all required answers, including
arbitrary unused values.

Finally use the zero-diagonal pattern of size $2n+1$ on columns
$X,Y,k$. Group rows by the group containing their missing column.
Enforce agreement within each group. For any bit of that group,
the corresponding row is independent of the bit, hence their
common value is too. Flipping one bit at a time gives precisely
the permitted views $(Yk,Xk,XY)$. Conversely copy each permitted
function onto every row of its group. This completes all lower
tests in \eqref{v:five}.

\section{From missing observations to upper bounds}\label{v:upper}

The reverse direction of the classification depends on which
rows remain after a choice. If two rows use unrelated large
addresses, fixing their answers is useful only if solutions below
them can be chosen independently at different address pairs.
Exclusion of all five patterns forces exactly the containment
needed for this gluing.

\begin{lemma}[Small remainder or a controlling pair]\label{v:split}
Choose $q\ge2$ so that the five templates in \eqref{v:five} are
absent at size $q$. Put $b=4q^2$. In any nonempty list of
remaining rows let $J$ be their intersection and $A$ a smallest
view by cardinality. Either $|A\setminus J|\le b$, or there is
a row $B$ with
\[
 |A\setminus B|,\ |B\setminus A|\ \ge 4q
 \quad\text{and}\quad
 A\cup B\subseteq D_i\quad\text{for every other row }i .
\]
The assertion holds also after any column deletions.
\end{lemma}

\begin{proof}
Take an inclusion-minimal cover of $A\setminus J$ by sets
$A\setminus D_i$. Each selected row misses a private column of
the cover, present in every other selected row. These columns
are distinct. If there were at least $q$ selected rows they
would exhibit the forbidden square with zero diagonal. Thus
when the small bound fails there is a selected $B$ missing
at least $4q$ columns of $A$. Minimal cardinality of $A$ gives
the opposite difference bound.

Consider a third row $C$. In each of the two differences choose
$q$ columns seen by $C$ if possible, and otherwise $q$ columns
missed by $C$. If precisely one group is seen, the three rows
on these columns give $(X,X,Y)$ after permutation. If neither
is seen, then
\[
 |C\setminus(A\cap B)|\ge |A|-|A\cap B|\ge 4q .
\]
Fewer than $2q$ of these columns lie in the two differences by
the preference for seen columns. Keeping $q$ outside the union
then gives $(X,Y,Z)$. In the remaining case both chosen groups
are seen. Any column of $A\cup B$ missed by $C$ can serve as $k$
in one of the two forbidden extra-column patterns. Thus every
such $C$ contains the union. All exclusions are hereditary.
\end{proof}

\begin{proposition}[Recursive pair test]\label{v:pair}
Under the five exclusions truth is decidable in deterministic
polynomial space.
\end{proposition}

\begin{proof}
Maintain a partial assignment to columns and some saved response
rules on the stack. A saved rule is either a constant on that
branch or a small table to be evaluated on specified columns
when they become known. Apply Lemma~\ref{v:split} to the active
matrix. Enumerate all assignments to $J$ universally. The active
rows all see $J$, so a solution for each setting gives a combined
solution by using that setting to select which functions to apply.
Previously saved rules are retained unchanged.

If $|A\setminus J|\le b$, try all tables on the remaining arguments
of $A$ existentially, saving each candidate for the whole recursive
call with that row removed. Each candidate has at most $2^b$
entries, a constant for this family. At a leaf with no rows
left, check the circuit for all settings of remaining columns,
evaluating every saved table on the appropriate arguments.

In the large case, $J=A\cap B$ by the containment in the lemma.
Put $P=A\setminus J$ and $Q=B\setminus J$. For each pair
$(p,r)$ of assignments on $P,Q$ and candidate bits $\alpha,\beta$,
recursively test the game with these columns fixed, the two
answers saved as $\alpha,\beta$ and their rows removed. Introduce
conceptual Boolean variables $a_p,b_r$ for the two response
tables. A failed recursive test imposes the binary clause
\[
 (a_p\ne\alpha)\lor(b_r\ne\beta).
\]
Any winning solution satisfies these clauses. Conversely a
satisfying assignment gives an allowed pair of answers at every
address pair, and hence a successful continuation for every
$(p,r)$. Each active row below this pair sees all of $P\cup Q$.
Its continuation functions therefore glue across address pairs,
while the two selected tables have precisely their required
separate views. This proves the reduction to binary clauses
even with previously saved rules.

A literal has polynomially many address bits. The implication
graph places edges $\neg x\to y$ and $\neg y\to x$ for each
clause $x\lor y$. Its adjacency can be tested by generating
candidate clauses and using the smaller recursive call. Mutual
reachability of a literal and its complement rules out a
solution. Conversely in its absence, order the strongly connected
components topologically and set a literal true exactly when
its component follows its complement's. A violation of an
implication and its contrapositive would force a cyclic strict
inequality in this order. Thus the criterion is exact.

If a path exists it has a simple witness with fewer edges than
vertices, allowing a trivial path for equality. Decide reachability
by enumerating intermediate vertices at a midpoint and testing
the two halves consecutively, halving a power-of-two length bound
down to one. The recursion depth is logarithmic in the vertex
count, hence polynomial. During a smaller game call only polynomial
space for the current graph and the current branch is suspended.
At most the original number of rows of such stages can be nested.
All existential and universal loops can be carried out by deterministic
enumeration with work space reused. This proves the claim without
bounding the total number of recursive tests by a polynomial.
\end{proof}

\subsection{When only bounded prefixes survive}

Suppose neither of \eqref{v:two} occurs either. Increase $q$
to witness all seven absences. In particular the large alternative
in Lemma~\ref{v:split} would already produce the two disjoint
addresses by trimming the differences. Thus it never has to be
used.

\begin{lemma}[Nested retained views]\label{v:prefix}
Remove a smallest remaining row repeatedly, retaining for it the
intersection of the rows still present just before its removal.
Each row loses at most $b=4q^2$ columns. The retained views form
a chain with at most $H=(2b+1)(q+1)$ distinct levels. One can
convert the game to a quantified circuit with at most $2H+1$
alternating blocks, replacing each original row by at most $2^b$
existential bits.
\end{lemma}

\begin{proof}
The loss bound follows from the preceding paragraph and the
chain is increasing because each intersection has fewer factors.
Choose one representative row per distinct level. At each level
after the first mark one newly gained column. On those levels
after the first, join an earlier level to a later one when the
later mark was present in the earlier original representative.
Each such mark belongs to the discarded part of that earlier row.
Thus any induced graph on $s$ levels has at most $bs$ edges.
Keep a vertex of degree at most $2b$ and discard it and its
neighbors from further consideration. Repeating gives an
independent set of size at least $s/(2b+1)$, applied to the
initial set of $s$ marked levels. The retained representatives
and marks give an actual staircase in the original matrix.
Every earlier mark is visible by nesting, the own mark is visible,
and no later mark is visible by independence. Exclusion at
size $q$ gives the asserted bound.

For each setting of the discarded arguments of one row, create
an existential bit with the retained view. A multiplexer indexed
by the actual discarded arguments recovers the original answer.
This is a bijection between response functions and lists of
functions on retained views. The new bits are used only in the
upper reduction, where no closure under row duplication is
needed. Place universal columns at their first visible level
and existential bits at their retained level after those columns.
Append any never-seen universal columns. Nested views give exactly
the ordinary prefix strategy condition. Empty blocks can be
omitted, proving the bound.
\end{proof}

Available alternating words themselves have length at most
$2H+1$. Indeed, on their matrices the procedure retains every
view exactly, since a least remaining view is contained in every
remaining row. Consecutive existential blocks in an alternating
word have distinct levels. We still have to rule out spurious
words introduced by the upper reduction. For this, small blocks
must be removed without allowing them to change which other
blocks count as small.

\begin{lemma}[Deletion of marked blocks]\label{v:delete}
In a quantified circuit with a bounded number of blocks, mark
any blocks of bounded size. There is a polynomial-time truth
preserving transformation deleting the marked blocks, retaining
the order of the rest with possibly enlarged block sizes and
then merging adjacent equal quantifiers. The bounds here are
fixed constants. The initial marks are never recomputed.
\end{lemma}

\begin{proof}
Process from left to right. For an existential marked block
take a disjunction over its assignments of separately renamed
copies of the suffix, using conjunction for a universal block.
This identity holds with all earlier variables fixed. Pull the
quantifiers of the copies out in parallel, concatenating each
set of corresponding blocks. Indeed for either connective and
either quantifier one may pull a quantifier out of one operand
if the other does not mention the bound variable, since the
Boolean domain is nonempty. The copies have disjoint bound
variables and the chosen ordering respects every copy's order.
Keep the corresponding blocks distinct until processing ends.
If the current size of a deleted block is $c$, this operation
multiplies remaining sizes by at most $2^c$. After boundedly
many steps, every initially bounded marked size is still bounded
by a constant depending only on the initial bounds. The total
growth factor is therefore constant. Merging adjacent equal
quantifiers is now legitimate.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{v:spectrum}]
The first two cases follow from the template lower bounds and
the algorithms above. In the third case choose $N$ so every
unavailable word through length $2H+1$ fails at size $N$.
There are finitely many such words and each failure persists
at larger sizes. Apply Lemma~\ref{v:prefix}, then mark existential
blocks of size less than $2^bN$ and universal blocks of size
less than $N+bNH$, measured before any deletions. Apply
Lemma~\ref{v:delete}.

For each resulting existential block, take one of its original
unmarked constituent blocks. Choose $N$ distinct original rows
there, possible because a row initially gave at most $2^b$
bits. For each resulting universal block, similarly choose one
original unmarked constituent. Discard its columns that were
originally visible in any earlier selected row. Such visibility
must have been discarded during nesting, since the column was
introduced later. There are at most $NH$ selected rows and at
most $b$ discarded bits per row, leaving at least $N$ columns.
Every later selected row sees all of them by nesting. Keeping
$N$ gives a copy of the resulting word at size $N$ in the
original matrix. This proves availability even when only one
kind of block survives. If no block survives use the empty word.

Conversely, a tagged instance for an available word can be
given exactly its prefix matrix by taking the template size at
least the maximum block size and deleting unused rows and
columns. The prefix equivalence follows from the strategy
description. Any shorter alternating word is a subsequence of
any longest one, since a shift of at most one letter suffices
to match its starting polarity. Inserting unused variables of
the omitted blocks therefore suffices in the target quantified
circuit. This proves the tagged equivalence.
\end{proof}

\begin{example}
Take the hereditary closure of the prefix templates
$\forall\exists$ and $\exists\forall$ together, at all sizes.
A nonempty rectangular matrix in the family has all entries
one or all entries zero. Neither type of constant matrix can
contain the other inside its positive dimensions. Both starts
of length two occur, but neither word of length three does.
The tag records which of two different quantified tests is
asked. Treating the two tests as if they must be performed on
one input would lose this distinction.
\end{example}

\subsection{Computing which case applies}

\begin{theorem}\label{v:effective}
For a finite forbidden-submatrix description the structural
outcome of Theorem~\ref{v:spectrum} is computable. For a total
membership program promised to describe a hereditary family,
the halting oracle suffices and is necessary in Turing degree.
For an enumeration of the family the corresponding degree is
the second jump. These claims concern the structural answer
including the longest words in the bounded case.
\end{theorem}

\begin{proof}
Choose $q$ at least two and at least the largest sum of the
two dimensions of a forbidden matrix, taking two for an empty
list. For a template with column groups, an occurrence of a
forbidden matrix at any larger size can be preserved by keeping
only used columns in each group, padding back to $q$ as needed.
Trim repeated row blocks in prefix templates the same way.
In either square template retain the union of used row and
column indices in order and pad to $q$. The selected submatrix
survives. Thus membership at size $q$ decides occurrence.
In the bounded case use $H$ as above and test the finite list
of words also at size $q$.

With a total membership algorithm, absence of a template can
be searched for and the halting oracle decides whether that
search succeeds. With an enumeration, occurrence asserts that
for every size some stage lists this code, allowing permutations.
The second jump decides this by using the halting oracle to test
each size and then asking whether a failing size exists. Missing
sizes can then be found with the same resources. This supplies
the common bounds and finite word tests.

For sharpness, allow arbitrary matrices with a cap on the number
of columns. Any fixed finite cap admits arbitrarily large single
existential blocks, no arbitrarily large universal block and gives
exactly the single existential letter as longest word. With no
cap the first case applies. For a given program allow a matrix
with $c$ columns when the program has not halted within the first
$c$ steps, taking zero columns always allowed. This is total
and hereditary, and the outcome detects halting. For an enumerated
family allow up to $c$ columns once a given enumeration of
integers has produced at least $c$ distinct values. Dovetail
all row counts, including zero-column matrices from the start.
The outcome detects infinitude. For a computable predicate
$R$, to test $\forall i\,\exists j\,R(i,j)$ enumerate $c$
when witnesses have appeared for every $i<c$. Infinitude
therefore computes the second jump. Indeed halting relative
to the ordinary halting oracle admits an existential-universal
description by guessing a finite halting transcript with witnesses
for affirmative oracle replies and verifying the negative replies
against every finite simulation time. Its complement has the
universal-existential form just tested.
\end{proof}

The finite test decides the classification of a whole family.
On the other hand the prefix expansion uses constants that may
grow by repeated exponentiation. Neither result asserts a
polynomial bound in the length of a variable forbidden list.

\section{Three responses, only clauses, and exact counts}\label{v:cnf}

The examples in \eqref{v:five} permit a circuit at the verifier.
One can test equality of long addresses there without using any
response. A conjunctive normal form (CNF) verifier with only
three response variables has no such supply of gate variables.
For instance, enumerating all pairs of equal strings to guard
a clause would require exponentially many copies. We show how
to conduct address comparisons and gate tests with the same
three responses and no universal bits visible to just one response.

\begin{theorem}[Three pairwise observations]\label{v:triangle}
Let $X,Y,Z$ be disjoint equal-length blocks of universal bits.
Use exactly the three Boolean responses
\[
 A(X,Y),\qquad B(Y,Z),\qquad C(Z,X)
\]
and an explicit CNF verifier of unrestricted clause length.
Truth is $\mathsf{NEXP}$-complete. Counting triples of functions
is $\#\mathsf{EXP}$-complete under parsimonious polynomial-time
reductions. The unrestricted-view CNF problems have the same
respective completeness for every fixed number of responses
at least three.
\end{theorem}

Here $\#\mathsf{EXP}$ counts accepting paths of nondeterministic
exponential-time machines. A parsimonious reduction returns an
instance with exactly the source count, without postprocessing.
Functions are counted extensionally, including their values at
every argument. Cheng et al.~\cite[Theorem~23 and Section~6]{vCheng}
give exponential-time hardness with six existential variables
in CNF and ask about three, four and five responses.
Theorem~\ref{v:triangle} answers those cases. Fung et al.~\cite{vFung}
study counting even with two responses using a broader reduction
convention. Exact counting here relies on uniquely determining
all auxiliary entries.

\subsection{An intermediate description with many edge tables}

Start with a circuit-view instance on $n$ universal bits.
Take $n\ge1$, adding a dummy bit hidden from every response
if necessary. Introduce a register for each input, each response
and each gate after reducing to fan-in at most two. Regard each
register $j$ as a function $f_j$ on full inputs. An input register
returns its designated bit. A response register must be constant
on strings agreeing on its view. Forbid each inconsistent tuple
of gate input and output values by a clause of at most three
register literals. Include a unit clause requiring the output.
The register functions correspond bijectively to winning response
tuples, because restriction onto each view is surjective and
every gate value is prescribed.

Make three independent copies of the universal address, denoted
$X,Y,Z$. Temporarily permit polynomially many named Boolean
tables on each pair of addresses, called a side. Each clause
may mention at most one table per side. A clause may additionally
be guarded by specified values of any universal bits. Compile
the guard by adjoining a disjunction of the mismatches. An
implication guarded by equality of two individual bits is split
into two cases specifying the common value. Below $U,V,W$ denote
the three endpoints in any order. Superscripts $UV$ and $VU$
specify the same side, with arguments in canonical order unless
the table is explicitly oriented.

\paragraph{Comparing specified bits.}
For each needed coordinate set $S$, comprising the full set and
all response views, fix an ordering of $S$. On each side introduce
flags $E_t^{UV}(S)$ for equality of the first $t$ coordinates in
that order. Force $E_0$ true. For $t>0$ with new coordinate $i$,
impose
\[
 E_{t-1}^{UW}(S)\land E_{t-1}^{WV}(S)\land [U_i=V_i]
        \ \Longrightarrow\ E_t^{UV}(S).
\]
Forbid $E_t^{UV}(S)$ at each individual mismatch among the first
$t$ coordinates. Induct on $t$. When the prefix agrees, choose
a third address agreeing on the preceding prefix. The two premise
flags must then be true, and the conclusion does not see the
third address. Universal testing thus forces the flag to be true
on this pair. When the prefix fails, mismatch clauses force false.
Conversely the intended flags satisfy every implication by
transitivity. This forces the entire tables uniquely. Write
$E^{UV}(S)$ for the final flag.

\paragraph{Representing a register.}
For each endpoint $U$ and register $j$ put a copy of its value
on each incident side. Equate the copies by two clauses.
For fixed $U$, the other two addresses vary independently,
so both copies depend only on $U$. On side $UV$ impose
\[
 E^{UV}(S)\ \Longrightarrow\ f_j(U)=f_j(V),
\]
reading the registers from $UW$ and $VW$ respectively.
Here $f_j$ temporarily denotes the appropriate endpoint value.
Use the full coordinate set for every register, identifying
the functions across endpoints. Additionally use the designated
view for each response, enforcing precisely the required
independence. Pin each input register to the prescribed bit
by two guarded implications. Each clause still uses at most
one table per side.

\paragraph{Testing three register literals.}
If one seeks to read three values at one common address, using
a further table for the equality guard would exceed the allowed
three sides. Take a register literal and write $F(U)$ for its
failure bit, available as a signed endpoint register. For each
of the six oriented sides store
\[
 M_t^{UV}=F(U)\land E_t^{UV}([n]).
\]
This specifies the intended value. We must force it without
reading two tables from one side. At zero equate $M_0^{UV}$
to $F(U)$ on $UW$. At each positive step impose
\[
 M_{t-1}^{UW}\land E_{t-1}^{WV}([n])\land[U_i=V_i]
             \ \Longrightarrow\ M_t^{UV}.
\]
Require a true mask to imply $F(U)$ on the other incident side,
and forbid the mask at each prefix mismatch. The induction
for the flags applies with the additional premise $F(U)$.
If $F(U)$ is false or a mismatch occurs, the mask is forced
false. Otherwise a third address witnessing the previous prefix
forces it true. All intended values satisfy the clauses.

Repeat literals to pad each register clause to length three.
For its three failure bits use the clause
\[
 \neg M_{n,1}^{XY}\ \lor\ \neg M_{n,2}^{YZ}
                          \ \lor\ \neg M_{n,3}^{ZX}.
\]
Off the diagonal a comparison fails. On $X=Y=Z$ this is the
desired clause. Every register, flag and mask has now been
specified at every possible entry by a source solution, and
the converse extraction recovers just such a solution. Only
polynomially many tables and clauses have been used. Mismatch
tests grow at most quadratically in $n$ per ordered coordinate
list and side.

\subsection{Replacing all named tables by three responses}

Private address bits selecting a name on each side would implement
the preceding description easily. To enforce exactly the indicated
pairwise views, we now avoid even such private indices.

\begin{lemma}[Identification of table copies]\label{v:identify}
Given a polynomial list of named tables on pairs of $n$-bit
addresses and guarded clauses using at most one table per side
per clause, one can construct a CNF verifier with exactly one
response per pair of extended addresses. The three extensions
have the same length and consist of logarithmically many bits
in the explicit description size including $n$. Satisfying
assignments of the named tables correspond bijectively to
satisfying triples of responses.
\end{lemma}

\begin{proof}
Append a tag to each endpoint. A response restricted to a fixed
pair of tags is now one whole table on the two original addresses.
Call this an edge between those tags. Every clause mentioning
specific edges is guarded by its endpoint tags using ordinary
universal literals. When three sides occur the tags must agree
at each shared endpoint. We arrange the edges to satisfy this
requirement.

\paragraph{Allocating the edges.}
At each endpoint reserve one low tag of each level $0$ through
$n-1$. All other tags are high and assigned level $n$. For every
original clause allocate three fresh high tags forming a triangle.
For each table used in it, place a copy at the corresponding
edge. For every name, even if unused, allocate a reference edge
with fresh high endpoints. We will identify each occurrence
edge with its reference by changing one endpoint at a time.
In addition to these data edges we will use specified high
edges for full equality comparisons. All edges incident to low
tags automatically serve as comparisons.

\paragraph{Forcing comparisons.}
For an edge designated for comparison let $t$ be the smaller of
its two levels. Force the response there to test equality of the
first $t$ bits of the original addresses. At $t=0$ require one.
At positive $t$ forbid one at any mismatch through position $t$.
Set the third tag to the low tag of level $t-1$. Require one on
the edge whenever both other edges are one and the two endpoint
bits at position $t$ agree. The other edges compare exactly $t-1$
bits. Induction as before gives the desired equivalence, since
a third address with matching prefix exists whenever the first
$t$ bits agree. This works as well for a high comparison at
$t=n$ and determines its values without touching a data edge.

\paragraph{Changing an endpoint.}
Suppose two edges of $XY$ have tag pairs $(a,b)$ and $(a',b)$.
Take a fresh high tag $c$ at $Z$. Use edges $(c,a)$ and $(c,a')$
on $ZX$ as full comparisons. Use $(b,c)$ on $YZ$ as an
intermediate data edge. If $A_{ab},B_{bc},C_{ca}$ denote the
tables at the indicated tags, impose
\[
 \begin{aligned}
 C_{ca}(z,x)&\ \Longrightarrow\
       \big(A_{ab}(x,y)=B_{bc}(y,z)\big),\\
 C_{ca'}(z,x)&\ \Longrightarrow\
       \big(A_{a'b}(x,y)=B_{bc}(y,z)\big).
 \end{aligned}
\]
Each implication uses two clauses on its own triangle. At
$z=x$ they identify both original tables pointwise. Moreover
every intermediate entry is determined, since every $z$ can
be used as $x$. Identical original tables extend by taking
$B_{bc}(y,z)=A_{ab}(z,y)$. The same construction with endpoints
permuted changes the other endpoint or works on any other side.

For each occurrence change first one endpoint to its reference
tag and then the other, using the same order for each name.
The mixed edge between the two changes is distinct from all
reference and occurrence edges, having one tag of each type.
Distinct occurrences on a given side have distinct clause tags
and there is at most one occurrence there per clause. Thus no
two mixed edges conflict. For each single change the auxiliary
third tag is fresh and dedicated to that change, so the two
comparisons and the intermediate data edge are free of other
assignments. These choices can all be planned before filling
the low comparison edges.

\paragraph{Accounting for unused entries.}
Impose every original guarded clause on its assigned triangle.
Force every unassigned high-high edge to zero. Each side now
has only polynomially many required tags, including two fresh
auxiliary tags per occurrence across all three sides. Choose a
common power of two large enough for the largest list and use
every remaining tag as a high tag subject to the same rules.
The total number of tag pairs is polynomial, including unused
ones. All comparisons and guards can be written in polynomial
size. A satisfying assignment restricts on the references to
a solution of the original clauses. Conversely the references
fix every occurrence, mixed edge and intermediate edge uniquely,
comparisons have predetermined values, and every remaining entry
is pinned. This proves the bijection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{v:triangle}]
Apply Lemma~\ref{v:tableau} in its circuit version. The register,
comparison and mask construction encodes the solutions by named
edge tables bijectively. Lemma~\ref{v:identify} gives the required
three responses on equally long blocks. Every address bit,
including every tag bit, is visible exactly twice. Composition
preserves the exact count, and existence is equivalent to a
positive count. Guessing the three tables in fixed order and
then checking every assignment gives the matching decision and
counting bounds. For a larger fixed number of responses, add
the required number of bits pinned identically to zero, with
any fixed allowed views. Their extension is unique.
\end{proof}

The construction provides a direct connection with the hereditary
classification. Its view matrices have three kinds of columns,
each visible to two responses. Delete all but one column in
one kind and retain arbitrarily many of each of the other two.
The resulting matrix is $(Xk,Yk,XY)$ up to permutations.
Thus the circuit classification predicts exponential hardness
for the hereditary closure. The CNF proof establishes more.
It uses the original equal-size triangle itself, constrains
the verifier syntax and preserves the entire number of solutions.
The single saved bit in the circuit proof did not have to be
specified outside its active branch for every table. In a
counting reduction such freedom could multiply the answer.
The entry-by-entry forcing above removes it.

\section{Linear observations over finite fields}\label{l:sec}

A parity check on several hidden bits can reveal a piece of
information that no individual bit provides. We now allow the
players to observe linear measurements. We obtain the same tests
as for coordinates, even though there may be no basis in which
all observations are coordinate projections.

Fix a finite field $F$ with $|F|\ge 2$. A universal move is a
vector $v$ in a finite-dimensional $F$-space $V$. Player $i$ sees
$L_i v$, where $L_i$ is an explicit matrix, and gives \emph{one
bit} as an arbitrary function of that observation. An explicit
Boolean circuit tests the move and all answers. We ask whether
the players can win for every move. We use fixed binary encodings
of field elements and explicit dimensions. The circuit is tested
only on valid moves. An answer need not respect any algebraic
operation.

The view of player $i$ is the row space $A_i\le V^*$. For any
view $A$ denote by $K_A=A^\perp$ its annihilator in $V$.
Two moves are indistinguishable for a player precisely when
their difference lies in the player's kernel. Each basis of
$A_i$ recovers all measurements by linear combinations, so this
description preserves the allowed strategies. In a plane, the
three lines spanned by the two coordinate forms and their sum
cannot all be spanned by subsets of one basis. Thus changing
basis once cannot in general recover the coordinate problem.

A restriction to $W\le V$ replaces each view by its image under
$V^*\to W^*$. Different views can coincide after restriction,
and we keep the corresponding players distinct. Call a nonempty
class of arrangements hereditary here if it is invariant under
linear isomorphisms and player permutations, and closed under
deleting players and restricting to arbitrary linear subspaces.
This is a stronger domain restriction hypothesis than closure
under deleting a named coordinate from one presentation.

\begin{theorem}[Linear views]\label{l:linear}
For every such class, on the promise of membership, the ordered
classification of Theorem~\ref{v:spectrum} holds with the same
templates of Definition~\ref{v:templates}, interpreting a
coordinate list as the span of the indicated coordinate forms
over $F$. In particular a fixed prefix at the last stage still
uses Boolean quantified circuit truth as its comparison problem.
A finite list of forbidden arrangements under these restrictions
gives an effective algorithm for the structural classification.
\end{theorem}

We prove the theorem in stages. Every coordinate lower bound
survives, since a circuit can accept automatically whenever even
one universal coordinate is outside $\{0,1\}$. On the binary
subcube the available answers are exactly the original functions,
and these extend arbitrarily elsewhere. The class of coordinate
patterns present is closed under coordinate deletions. The lower
bounds of Theorem~\ref{v:spectrum} therefore apply to this
subclass. Conversely the general nondeterministic exponential
upper bound follows by guessing tables on the observation images
and evaluating all moves. What remains is to prove the upper
bounds when whole families of coordinate patterns are absent.
The problem is to find small coordinate configurations inside
arrangements of possibly noncoordinate spaces.

\subsection{Extracting coordinate restrictions}

Suppose each of the first five templates is absent at a common
size $q\ge2$. This is possible when none occurs at all sizes,
by restriction from larger to smaller sizes. Put $b=4q^2$.

\begin{lemma}\label{l:least}
Let $A$ be a view of minimum dimension in an arrangement with
at least one player and let $J$ be the intersection of all
views. Either
\[
 \dim A-\dim J\le b
\]
or there is another player with view $B$ such that
\[
 \min(\dim A,\dim B)-\dim(A\cap B)\ge 4q
\]
and every player other than this pair sees all of $A+B$.
\end{lemma}

\begin{proof}
Select an inclusion-minimal sublist $B_1,\ldots,B_t$ of the
other views for which $A\cap\bigcap_i B_i=J$. For each $i$
there is a functional
\[
 f_i\in A\cap\bigcap_{j\ne i}B_j,\qquad f_i\notin B_i .
\]
Choose $v_i\in K_{B_i}$ with $f_i(v_i)=1$, possible by
annihilator duality and scaling. Then $f_i(v_j)=\delta_{ij}$.
The $v_i$ are independent. On their span the view $B_i$
annihilates its own vector and includes every other coordinate
functional. Thus $t\ge q$ would give the forbidden zero-diagonal
template. Since the map
\[
 A/J\longrightarrow\bigoplus_i A/(A\cap B_i)
\]
is injective, failure of the small bound gives some $B=B_i$
with $\dim A-\dim(A\cap B)\ge4q$. Minimum dimension gives the
other inequality.

Suppose a third player with view $C$ fails to see $A+B$.
Write $W=K_A\cap K_B$ and choose $k\in K_C\setminus W$.
Choose complements
\[
 K_B=P\oplus W,\qquad K_A=Q\oplus W .
\]
Then $P+Q+W$ is a direct sum. The dimensions of $P,Q$ are
$\dim A-\dim(A\cap B)$ and $\dim B-\dim(A\cap B)$
respectively. On $P+Q$ the two players see precisely the
first and second spaces.

We may have to include $k$ as a further coordinate. If $k$
lies in the direct sum above, write $k=p+r+w$ in its three
components. Shrink $P$ to a hyperplane missing $p$ if $p\ne0$,
and likewise $Q$ to a hyperplane missing $r$ if $r\ne0$.
When $k$ is outside the sum no shrinking is needed. Call the
resulting spaces $P',Q'$. Their dimensions are at least $4q-1$.
The vector $k$ is independent modulo $W$ of $P'+Q'$.
Moreover on $P'+Q'+Fk$ the first player sees precisely $P'$
and possibly the separate $k$ coordinate. Indeed, if $k$ is
visible to $A$ but its image can be canceled by a vector of
$P'$, then $k\in P'+K_A$, contrary to the construction.
The second player satisfies the analogous statement for $Q'$.
At least one player sees $k$.

Let $c$ be a measurement map of row space $C$.
Consider its ranks on $P'$ and $Q'$.
\begin{enumerate}
\item If one rank is at least $q$ and the other below $2q$,
choose a $q$-space on the first side on which $c$ is injective,
and a $q$-space in its kernel on the other side. The latter
exists by the dimension bound. On their sum we obtain
$(X,X,Y)$ up to permutation.
\item If both ranks are at least $2q$, choose a $q$-space $X$
on the first side with injective image. On the second side
the rank modulo $c(X)$ is at least $q$, so we may choose
$Y$ there of dimension $q$ with independent image modulo
$c(X)$. On $X+Y+Fk$ the third player reads both blocks and
misses $k$. We get $(Xk,Y,XY)$ or $(Xk,Yk,XY)$ up to
permutation.
\item Otherwise both ranks are less than $q$. The ranks on
$P,Q$ are at most $q$ each. But
\[
 \operatorname{rank}(c|_{K_A+K_B})
 =\dim C-\dim(C\cap A\cap B)\ge 4q .
\]
Here minimum dimension gives the inequality. Hence $c$ has
rank at least $2q$ on $W$. Choose a $q$-space there with
injective image and a $q$-space killed by $c$ in each of
$P',Q'$. On their sum the views are $(X,Y,Z)$.
\end{enumerate}
Every case contradicts the exclusions, which proves the lemma.
\end{proof}

Notice that minimum dimension was used for the third player
as well. A third view of very low dimension should be processed
as a short table before trying to extract three addresses.

\subsection{Polynomial space on affine fibers}

At each stage with views left, choose a basis of $J$ and
branch universally on its values. Every remaining player can
compute those values, so strategies on distinct branches can
be combined by inspecting the observation. In a branch, the
possible moves form an affine translate of $J^\perp$. Choose
an origin and a basis of the latter space. Subtracting the
known translation from every observation gives exactly the
linear restriction permitted by heredity. Keep the affine
embedding into the initial space for the final circuit test.

In the small case of Lemma~\ref{l:least}, guess a table of at
most $|F|^b$ bits for the selected player on this branch.
The table is fixed before any further branching. Record its
linear address map and offset and remove this player. Truth is
the disjunction over those table choices. When all players
have been removed one simply enumerates every remaining move
and checks the circuit using the recorded answers. A recorded
answer may be a function of a residual move. Evaluating it
inside the final check conveys no new information to any
remaining player.

In the other case $J=A\cap B$. Extend a basis of $J$ to bases
of $A$ and $B$ separately. The two added lists are independent
together modulo $J$. Their values in this branch range over
the full product of two address spaces. Each player of the
pair sees just its own address in addition to the common
information. Every later player sees both addresses.

Introduce a Boolean variable for each answer at each address
of each player in the pair. For each pair of addresses and
each choice of their two Boolean answers, make a recursive
test with the two players removed, on the corresponding
affine fiber. Failure forbids this answer pair by a binary
clause. A winning strategy supplies a satisfying assignment.
Conversely, for a satisfying assignment, each address pair
has a solution of its residual problem with the specified
answers. The later players can combine these solutions
because they see the pair. This last implication would fail
if they were asked to choose between residual tables without
seeing the addresses.

As in the two-response recursion of the proof of \ref{v:pair},
the implication graph of this formula has vertices of
polynomial bit length. Adjacency can be recomputed by the
recursive test. Directed reachability by bisection of paths
of length at most the number of vertices stores a polynomial
stack at this level. A recursive call for adjacency removes
two players, and the short-table branch removes one. Thus
the total depth of nested polynomial stacks is polynomial.
All field arithmetic, offsets, embeddings and address bases
fit in polynomial space. The lemma is algorithmic here.
Test the minimum dimension first and, if needed, scan pairs
for the two dimension inequalities and the containment of
their sum in the remaining views. This proves the required
polynomial-space upper bound.

\subsection{The reduction to finitely many quantifier prefixes}

Suppose also that the disjoint pair and the staircase fail at
size $q$, increasing $q$ and $b$ if needed. The second case
of Lemma~\ref{l:least} is now impossible, since $q$-spaces in
$P,Q$ would already give the pair. In the original dual space,
repeatedly take a minimum-dimensional view among the remaining
players, retain for that player only the intersection of the
remaining views including itself, and remove it. The retained
spaces increase under inclusion. Each original view has at
most $b$ additional linear forms beyond its retained space.

Take a basis of $V^*$ adapted to this flag. Each player now
reads a prefix and at most $b$ extra forms. The extra forms
may depend on many coordinates later in the basis. The next
observation explains why this is harmless.

\begin{lemma}[Restriction inside successive blocks]\label{l:block}
Partition the primal coordinates dual to the adapted basis
into consecutive blocks so that the retained views of $m$
selected players end at block boundaries. In each block we
can choose a subspace of codimension at most $bm$ such that
on the direct sum of the chosen subspaces each selected
player reads exactly the restriction of its retained prefix.
One can shrink the chosen subspaces independently.
\end{lemma}

\begin{proof}
In each block intersect the kernels of all additional forms
of the selected players restricted to the block. There are
at most $bm$ equations. They vanish on the resulting direct
sum by linearity. A player who read the whole of a block can
still decode every coordinate of any chosen basis of its
subspace. No other block contributes additional information.
\end{proof}

The number of distinct retained dimensions is at most
\[
 H=q(bq+1)+1 .
\]
Otherwise there are $q$ representatives with dimensions
increasing by at least $bq+1$ at each step starting at zero.
For example, among positive dimensions in order take every
$(bq+1)$-st. On the successive increments choose one dimension
each by Lemma~\ref{l:block}, setting the unused tail to zero.
The representatives now read the staircase, a contradiction.

For each player replace the answer by a table indexed by the
values of its additional forms. This gives at most $|F|^b$
Boolean answers with the retained prefix. Use a selector in
the testing circuit to read the entry indicated by the actual
values of the forms. This replacement is exact. A strategy
defines the table at each prefix, and each table defines a
function of the allowed observations. In the prefix problem
the table is an existential block following that prefix.
Thus the resulting alternating word has length at most
$2H+1$. Every available word obeys the same bound, since a
nested list loses no dimensions when intersections are taken
in minimum-dimension order.

Choose $N\ge1$ so every unavailable word through this length
fails at size $N$. Such a common size exists by restriction
of larger templates. Before deleting any blocks, mark for
deletion each existential block of size less than $|F|^b N$
and each universal block of fewer than $N+bNH$ field symbols.
Delete by the independent copies of Lemma~\ref{v:delete}.
Explicitly, disjoin over an existential assignment or conjoin
over a universal assignment with a separately renamed suffix
for each choice. The suffixes can be quantified in parallel
since their bound variables are disjoint. Only boundedly many
constant-size blocks were marked, so the expansion remains
bounded by a constant depending on the class and the field.
Merge adjacent blocks of the same kind at the end. Replace
each remaining universal field symbol by a bounded number of
universal bits decoding onto $F$ by a fixed surjection. A
strategy using the bits can be restricted to one representative
per field element, which proves exactness in the potentially
problematic direction.

We must check that the shortened word is available in the
original class. From one unmarked original constituent per
surviving existential block select $N$ distinct original players,
possible by the bound on table size before any deletion. There
are at most $NH$ selected players. For each surviving universal
block take one unmarked original constituent. Within it retain
an $N$-space using Lemma~\ref{l:block} with all selected
players, putting every unused coordinate to zero. The cost
is at most $bNH$ dimensions per constituent. Each selected
player sees exactly the chosen universal blocks preceding its
own position. This exhibits the word at size $N$, proving
availability. Neither the expansion into tables nor the copies
in the deletion argument have been assumed to be closure
operations for the class.

\subsection{Computing the tests from finite obstructions}

For an explicit finite arrangement, a given forbidden pattern
can be tested by enumerating injections of the forbidden
ambient space, matching distinct rows, and comparing the
pulled back row spaces. All sets in this search are finite.
Let $r$ bound the dimensions and row counts of all forbidden
patterns and take $r\ge2$. We claim it suffices to test
each template at size
\[
 q=(r+1)^2 .
\]
Suppose a larger template contains an obstruction. It uses at
most $r$ players and restricts the universal space to a subspace
of dimension at most $r$. In each named block seen entirely or
not at all by the selected players, an invertible change of
coordinates sends the projection of that subspace into at most
$r$ positions. This gives the claim for grouped templates and
prefixes, keeping a distinguished extra symbol separate and
keeping enough players in each group.

For the zero-diagonal matrix first keep the positions indexed
by selected players. Every other position is visible to all of
them, so another $r$ positions suffice. For the staircase,
cut the universal positions just after each selected player's
endpoint. The at most $r+1$ resulting intervals have constant
visibility for the selected players. On each nonempty interval
keep at most $r$ positions after the change of basis, retaining
at least one position to serve as endpoint on each interval
ending at a selected player. This works even for zero projection,
and an endpoint may serve as a coordinate of a nonzero
projection. Preserve interval order and insert unused positions
at the end to reach size $q$. The selected players at the new
endpoints have precisely the required pulled back views. These
basis changes need preserve only the selected rows, since all
others are deleted. This proves the compression claim.
Apply it first to the five tests and then, when needed, to the
next two. In the last case use the displayed bound on $H$ and
the same size $q$ for each remaining prefix test. This finishes
the proof of Theorem~\ref{l:linear}.

\begin{example}
In a class where every player misses at most one dimension of
$V^*$, the number of missing dimensions per player gives little
information by itself. Allowing all arrangements with this
property gives the entire zero-diagonal family and hence
nondeterministic exponential time completeness. Requiring in
addition that all views coincide gives only one common
observation and at most one further universal symbol. That
symbol can be eliminated by a bounded conjunction, and a
universal block followed by an existential block is available
at every size. The problem is then $\Pi_2^P$-complete.
Both classes are hereditary under the stated restrictions.
\end{example}
\section{Communication on a fixed computable graph}\label{l:wires}

A finite universal address can select a row of a table with
exponentially many entries. We next ask what can be encoded if
there are countably many local checks and an answer at one
location is reused at a neighbor. The principal distinction
will be whether arbitrarily large values can pass along a
single connected component.

Fix a nonempty simple undirected graph $G$ on a computable
subset of $\mathbb N=\{0,1,\ldots\}$. Require an algorithm
returning the complete finite list of neighbors at each vertex.
Each edge is a wire carrying either a bit or a natural number.
Its type is computable. Call a wire of the second type
\emph{open}. This terminology denotes permission to carry an
unbounded value. It does not refer to a topology on edges.
Write $G_o$ for the spanning subgraph of open wires, including
isolated vertices.

A program enumerates forbidden records. One record specifies a
vertex and one tuple of values on all its incident wires in
increasing neighbor order. Malformed records are ignored. An
assignment chooses a value of the allowed type for each wire,
the same at both ends. It wins if no enumerated record is
matched. The assignment is not required to be computable.
Write $\mathcal A(G)$ for the set of program indices admitting
a winning assignment on this fixed typed graph. This is an
existence question about a single assignment meeting all checks.

We use the arithmetical hierarchy on natural number indices.
A $\Pi^0_1$ predicate has a universal number quantifier over
a computable matrix, a $\Sigma^0_2$ predicate has prefix
$\exists\forall$, and a $\Pi^0_3$ predicate has prefix
$\forall\exists\forall$. Several numbers in one block can be
coded by a single number. A lightface analytic, or
$\Sigma^1_1$, predicate has an existential function quantifier
over an arithmetical relation with access to that function.
Completeness here means computable many-one completeness.

The computational presentation of infinite graphs matters in
recursive graph theory \cite{lGH}. For a comparison with
analytic hardness by infinite local arrangements see the
recurring domino problem \cite{lHarel}. Here the enumerator
may distinguish individual vertices, and acceptance includes
no separate recurrence condition. In particular no fixed
finite rule set for a homogeneous tiling is presumed.

\begin{theorem}[Four communication regimes]\label{l:four}
For each fixed typed graph as above, $\mathcal A(G)$ has the
following exact completeness classification.
\[
\begin{array}{ll}
\text{Open wires and their components}&\text{Complete class}\\ \hline
\text{None}&\Pi^0_1\\
\text{Finitely many, at least one}&\Sigma^0_2\\
\text{Infinitely many, all components finite}&\Pi^0_3\\
\text{An infinite component}&\Sigma^1_1
\end{array}
\]
Only the open subgraph is used in the component tests.
\end{theorem}

The fixed-graph convention allows a finite list of distinguished
edges or a particular vertex to be built into a reduction when
its existence is known. It makes no claim that a suitable root
can be found uniformly from an arbitrary graph index.

\subsection{Finite information and compactness}

We will use two elementary facts throughout. First, a prohibition
on a partial incident tuple can be implemented by enumerating
all its completions at that vertex. There is an effective listing
because the complete finite neighborhood and the wire types are
available. If there are many such requirements, dovetail the
listings, meaning that by stage $s$ the first $s$ active searches
each receive a further step. The compilation excludes exactly
the assignments satisfying any of the partial prohibitions.

Second, suppose a countable family of conditions on bit
assignments each depends on just finitely many bit wires.
If every finite subfamily has a simultaneous solution, so does
the entire family. Indeed choose a solution to each initial
segment, extending arbitrarily to unused coordinates. Pass to
an infinite subsequence constant on the first coordinate, then
on the next, and so on. The stabilized values satisfy each
condition, since it consults only finitely many coordinates
and the original indices in any infinite subsequence are
unbounded. With finitely many coordinates one stops after
those finitely many extractions. This compactness argument
requires no effective method for testing the conditions.

With no open wire, at any given stage only finitely many
records have appeared. Testing whether some bit assignment
survives them is computable by finite enumeration. The
compactness argument shows that survival at every stage
suffices. For hardness, given a predicate $\forall s\,R(e,s)$,
forbid all tuples at a fixed vertex if a failing test is found.
This works even at an isolated vertex, whose only tuple is the
empty one. This proves the first row of Theorem~\ref{l:four}.

With a positive finite number of open wires first choose a
finite tuple of their values, using a hardwired list of the
wires. The first argument then gives a universal stage test.
Conversely, for a test $\exists m\,\forall s\,R(e,m,s)$ fix one
open wire. For each $m$ forbid that value there upon discovery
of a failing $s$. A surviving value exists exactly in the
positive case. This proves the second row.

The enumeration convention is essential. With a finite
explicit list of forbidden tuples, only finitely many wires
are mentioned. On each open wire one need only consider the
listed values and one fresh value, since all unlisted values
have identical effects on every test. Finite exhaustive search
then decides the question even on an infinite graph.

\subsection{Infinitely many finite components}

Suppose there are infinitely many open wires and every
component of $G_o$ is finite. Starting at any vertex, a
breadth-first search along open wires eventually exhausts
the component. Completeness of the neighbor lists is used
to recognize termination. No bound on the sizes of finite
components is needed.

For a component $C$, put in its boundary all bit wires incident
with any of its vertices, including bit wires with both endpoints
in $C$. For each assignment to this finite boundary ask if a
tuple of values on the open wires of $C$ avoids all prohibitions
at vertices of $C$. This is a $\Sigma^0_2$ condition. The tuple
is finite, and after fixing it a universal stage test suffices.

For a finite list of components, the analogous condition uses
a single assignment on the union of boundaries and one tuple
of all the internal open values. It is still $\Sigma^0_2$.
Require this condition for every finite list, using for instance
lists of starting vertices to compute the components. Duplicates
are discarded. This gives a $\Pi^0_3$ test. To see sufficiency,
regard each component's allowable boundary assignments as a
condition on global bits. Their individual membership may be
hard, but each concerns only finitely many coordinates. The
finite-list test gives compactness on the bits. Having fixed
common bits, choose the least coded acceptable internal tuple
separately in each component. Distinct components have no
common open wires. These choices and the bits together satisfy
the whole enumeration.

For hardness list distinct open wires effectively without
repetition. There are infinitely many, so each requested index
is eventually reached. To implement
\[
 \forall i\,\exists m\,\forall s\,R(e,i,m,s)
\]
forbid value $m$ at wire $i$ whenever any counterexample $s$
is found. No relation among different wires is imposed. This
proves the third row, even for an open matching with infinitely
many edges.

\subsection{An infinite component transmits a branch}

A single function on wire codes specifies a potential solution.
Checking its type and every enumerated record is arithmetical,
so $\mathcal A(G)$ is always analytic. We give the reduction
for the last row in full.

A tree on $\mathbb N$ is a prefix-closed set of finite sequences
of natural numbers. For background on computable trees and
analytic predicates see \cite{lHjorth}. Every lightface analytic
predicate reduces uniformly to the existence of an infinite
branch of a computable tree. To see this, put the arithmetical
part after its function quantifier in number prenex form. For
each existential number choose a function of the preceding
universal numbers, taking for instance the least witness that
makes the remaining quantified suffix true whenever a witness
exists. These choices need not be effective. Conversely, any
such functions satisfying the resulting universal tests
witness the original sentence. Encode these functions and the
original function in a single function $f$ by disjoint pairing
codes. The predicate now reads
\[
 \exists f\in\mathbb N^{\mathbb N}\ \forall i\ P(e,f,i)
\]
where $P$ is a terminating oracle computation for each total
$f$. Keep a sequence of length $k$ in the tree unless one of
the tests $i<k$ reports failure within $k$ steps using only
queries below $k$ answered by that sequence. A query outside
the prefix leaves that test undecided. Rejection persists on
extension. This is a computable tree, and a failing test on
any total function is witnessed by some sufficiently long
prefix. Its branches are therefore precisely the acceptable
functions.

Choose a root in an infinite component of $G_o$. Enumerate
a breadth-first spanning tree there, selecting the first edge
discovering each new vertex as its incoming edge. At depth
$k\ge1$ require the incoming wire to carry a code of a
length-$k$ sequence of the computable tree just constructed.
At every nonroot vertex require each outgoing tree wire to
carry an extension of its incoming sequence. These are
enumerable local checks. As soon as a tree edge is discovered,
one can enumerate the violations of its node condition and
its relation to the preceding edge if there is one. No claim
that some future discovery never occurs needs to be checked.

A branch in the computable tree supplies values by assigning
its prefix of length $k$ to every incoming edge at depth $k$.
Other wires can be filled arbitrarily. Conversely the spanning
tree has an infinite ray from the root. Indeed at each vertex
with infinitely many descendants at least one of its finitely
many children has infinitely many descendants. Following
such children yields the ray, with no computability assertion.
The corresponding edge labels form nested sequences of
unbounded length, hence yield a branch. This proves the last
row and completes Theorem~\ref{l:four}.

\begin{corollary}[Restriction of the signal alphabet]\label{l:close}
If a computable subset of the open wires is made binary, there
is a computable reduction of the restricted index problem to
the original one preserving the winning assignments literally
under the inclusion of alphabets. A finite succession of such
restrictions has the same effect as their union.
\end{corollary}
\begin{proof}
Copy records valid for the restricted graph, ignoring those
malformed for it. On each designated wire additionally forbid
every value greater than one by enumeration at one endpoint.
The resulting assignments have exactly the required types and
satisfy exactly the copied constraints. Iteration imposes all
the same value bounds as the union.
\end{proof}

\section{Which communication phase diagrams occur?}\label{l:inverse}

Theorem~\ref{l:four} answers a forward question. Given a
particular set of open wires, how complicated is acceptance?
The inverse question asks which collections of such answers
can coexist as several resources vary. A construction for
each budget separately would be insufficient. The same wire
must retain its cost as the budget changes.

Fix $d\ge1$ and write
\[
 \mathcal D=(\mathbb N\cup\{\infty\})^d
\]
in coordinatewise order. The symbol $\infty$ has an explicit
code, and all comparisons are decidable. A wire is permanently
binary or bears a computably given finite cost vector
$c\in\mathbb N^d$. At budget $a\in\mathcal D$ the latter wire
is open exactly when $c\le a$. Define three sets of budgets
\begin{align*}
 E&=\{a:\text{at least one wire opens}\},\\
 M&=\{a:\text{infinitely many wires open}\},\\
 I&=\{a:\text{there is an infinite open component}\}.
\end{align*}
By local finiteness the three sets are nested. The four regions
outside $E$, in $E\setminus M$, in $M\setminus I$ and in $I$
are precisely the four rows of Theorem~\ref{l:four}.

\begin{theorem}[Simultaneous realization]\label{l:budget}
The possible triples are exactly the upward sets
$I\subseteq M\subseteq E\subseteq\mathcal D$ such that
\begin{enumerate}
\item $E$ is a computably enumerable union of principal upward
sets generated by finite vectors,
\item $M$ is $\Pi^0_2$, and
\item $I$ is $\Sigma^0_2$.
\end{enumerate}
All triples can be realized on the same connected tree of
maximum degree three. It has a one-way infinite path as spine
and a separate one-way infinite tooth starting at each spine
vertex. All spine wires are permanently binary. The cost
algorithm is uniform from presentations satisfying the stated
hypotheses.
\end{theorem}

For a fixed finite dimension the effectiveness clauses deserve
some care. Abstractly every upward set in $\mathcal D$ has
finitely many minimal generators, possibly with infinite
coordinates. Indeed every infinite sequence in $\mathcal D$
has an infinite coordinatewise nondecreasing subsequence.
For each coordinate successively, either a value repeats
infinitely often or one can extract strictly increasing
finite values. Thus minimal elements cannot be an infinite
antichain. Each element dominates a minimal one since a strict
descending sequence would contradict the same subsequence
property. If minimal generators were always supplied, the
membership tests would be immediate. The uniform content of
the theorem is that no extraction of those lists is required
from the given predicate indices. For $E$ there is the further
restriction that an activation at an infinite budget must
already have a finite witness.

\begin{proof}
For necessity, enumerate the wire costs to generate $E$.
Arbitrarily many distinct active wires are certified by a
universal demand for a number of wires followed by a finite
witness. This gives $M$. For $I$ the test is
\[
 \exists x\in V(G)\ \forall r\in\mathbb N\quad
          |B_o(x,r)|\ge r+1 ,
\]
where $B_o(x,r)$ is the ball in the open subgraph consisting
of vertices reachable in \emph{at most} $r$ open steps. Each
such ball is computable and finite. In an infinite component
there is a vertex outside each ball and a shortest path to it
witnessing the bound. In a finite component it fails for large
$r$.

For sufficiency let the supplied predicates have the forms
\[
 M(a)\iff\forall u\,\exists v\,R(a,u,v),\qquad
 I(a)\iff\exists z\,\forall s\,P(a,z,s)
\]
with computable matrices. Let the generator enumeration for
$E$ emit at most one vector per step by a standard scheduling
of its outputs. List all budgets $a_0,a_1,\ldots$ in increasing
order of maximum finite coordinate, with maximum zero when
all coordinates are infinite. Break ties effectively. Each
finite coordinate of $a_i$ is at most $i$, since each smaller
possible maximum occurs.

\paragraph{A common test for activation.}
For $k\in\mathbb N$ and a finite vector $c$ with all coordinates
at most $k$, run the following partial test $H(k,c)$.
\begin{enumerate}
\item Wait for a generator of $E$ dominated by $c$.
\item For every $i<k$ with $c\le a_i$, and every $u\le k$,
wait for a $v$ satisfying $R(a_i,u,v)$.
\end{enumerate}
Declare success when all searches are complete. This test
may run forever. We will use two consequences.

First, if $a\notin M$ there is a level beyond which no test
$H(k,c)$ with $c\le a$ succeeds. Indeed take the index of $a$
and a failing universal demand $u$ for it. All sufficiently
large levels include that failed search.

Second, for $a\in M$ write $c_k(a)=\min(a,k)$ coordinatewise,
taking $\min(\infty,k)=k$. Then $H(k,c_k(a))$ succeeds for
all sufficiently large $k$. A finite generator below $a$
exists by $M\subseteq E$ and is eventually below $c_k(a)$.
If $i<k$ and $a_i\ge c_k(a)$, then $a_i\ge a$. In fact a
finite coordinate of $a_i$ is strictly less than $k$, so it
cannot dominate any truncated coordinate equal to $k$.
All other coordinates of the truncation equal those of $a$.
Upward closure of $M$ now supplies all demanded witnesses.

\paragraph{First group of teeth.}
Partition the teeth effectively into three infinite groups.
In the first group, filter the generator enumeration, retaining
an emission only if no earlier retained vector is below it or
equal to it. The subsequence argument preceding the proof
shows that only finitely many vectors are retained. Their
upward sets still cover $E$, since each rejection has a
retained predecessor below it. Use the first edge of the
tooth indexed by the emission step at the retained cost.
Every other edge in this group is permanently binary. To
decide the cost on a specified tooth, simulate only through
its step. We do not have to know when the last retention
has occurred. This group realizes nonemptiness and cannot
by itself give infinitely many open wires.

\paragraph{Second group of teeth.}
Dovetail $H(k,c)$ over all eligible pairs. Emit $c$ once per
successful pair, with distinct output steps. Again use only
the first edge of the tooth indexed by that output step,
and leave an unused step binary. Each cost arises from a
successful test and hence activates only in $E$. A budget
in $M$ opens infinitely many such wires by the second
consequence above, one for each sufficiently large level.
A budget outside $M$ opens only finitely many by the first
consequence and the finite number of eligible vectors per
level. No open component of this group has more than one
edge.

\paragraph{Third group of teeth.}
Index these teeth by triples $(i,z,p)$, where $p$ denotes a
step of the original generator enumeration. If step $p$ does
not emit a vector $g\le a_i$, keep this tooth permanently
binary. Otherwise set
\[
 k_0=1+\max\big(\{i,z,p\}\cup\{g_j:1\le j\le d\}
                 \cup\{(a_i)_j:(a_i)_j<\infty\}\big).
\]
Use levels $k_0,k_0+1,\ldots$ in order along the tooth.
At level $k$ check all $P(a_i,z,s)$ with $s\le k$.
If any fails the edge is permanently binary. Otherwise run
$H(k,c_k(a_i))$ concurrently with the search for any failed
$P(a_i,z,s)$. If the first succeeds strictly before the second,
assign cost $c_k(a_i)$. In all other terminating cases make
the edge permanently binary.

This is a total cost algorithm. A false witness $z$ eventually
fails, so the race always terminates in that case. A true
witness gives $a_i\in I\subseteq M$. The choice of $k_0$
ensures that the specific $g$ is dominated by $c_k(a_i)$ at
every level used, and the second part of $H$ succeeds by the
coordinate argument above. Thus a true witness with a valid
emission gives a full open tooth at budget $a_i$. Every budget
in $I$ has such a tooth by taking its own index, a true
witness and an emission guaranteed by membership in $E$.

Conversely, a false witness has only finitely many potentially
open edges on its tooth because the preliminary bounded checks
eventually fail. Since spine edges are binary, an infinite
open component must lie along a single tooth with a true
witness. Its levels are unbounded. To dominate $c_k(a_i)$
at unbounded levels the budget must dominate $a_i$, including
every infinite coordinate. Hence the budget is in $I$.

Finally, all costs from this group have passed $H$. Each
level is used only finitely many times across the group since
$k_0$ exceeds all three indices. Thus budgets outside $M$ gain
only finitely many open edges by the first consequence of
the test, and budgets outside $E$ gain none. The three groups
therefore realize the required sets simultaneously.
\end{proof}

\subsection{Classifying the graph presentations}

Returning to the same fixed tree, now give a program for a
total binary type map on its edges, without a varying budget.
The classification task outputs the row of
Theorem~\ref{l:four}. This task asks about the machine itself.
Its input contains no enumeration of prohibited tuples.

\begin{theorem}\label{l:jump}
On the promise of total type maps, detecting the last row is
$\Sigma^0_2$-complete. The function returning the row is
computable with the second Turing jump, and any oracle
computing it on all promised inputs computes that jump.
\end{theorem}

\begin{proof}
For the upper bound, a subtlety is that simulating an
arbitrary program for a type map need not terminate off the
promise. For the last row use a root and require that there
be no completed finite ball computation refuting the bound
in the proof of Theorem~\ref{l:budget}. This is an existential
root followed by a universal bounded simulation test and
agrees with the required property on total maps. Infinitely
many open edges can be tested by demanding for each integer
a finite computation displaying that many distinct open
edges. Nonemptiness is an existential computation test.
The second jump decides these three tests.

For precision, the first jump is the halting set, and the
second is the halting set for machines with a first-jump
oracle. A second-jump machine test can express
$\exists z\,\forall s\,P(e,z,s)$ by searching for $z$ and
using the first jump to test whether a failed $s$ exists.
Conversely a halting computation relative to the first
jump has a finite transcript, with finite halting certificates
for the positive answers. Validity of all negative answers
is a universal time test. Hence such halting has exactly
the required existential-universal description. Taking
complements also decides the universal-existential tests.

For hardness use permanently binary spine edges. Make the
edge at position $k$ on tooth $z$ open precisely when
$P(e,z,s)$ holds for every $s\le k$. This is a total type
algorithm. An infinite open component exists exactly when a
true witness $z$ exists. This proves both hardness assertions.
\end{proof}

The other two structural tests are sharp as well. Opening
one isolated edge at the step of halting gives existential
hardness for nonemptiness. For a universal-existential
predicate $\forall u\,\exists v\,R(e,u,v)$, enumerate $k$
once all $u<k$ have witnesses. Issue one isolated opening
per distinct output, again indexed by emission step. Infinitely
many openings occur precisely in the positive case.

\begin{example}[Counts do not determine transmission]
In one budget dimension place costs $1,2,\ldots$ on successive
edges of one tooth and make every other edge binary. Compare
this with placing the same costs on the first edges of
different teeth. At every finite budget the two graphs have
the same number of open wires. This holds also at infinity,
where both counts are infinite. The first index problem at
infinity is analytic complete while the second is
$\Pi^0_3$-complete. The distinction comes from the possibility
of reading a growing sequence of mutually consistent prefixes
along a path.
\end{example}

\section{Detecting generators and measuring deletion}\label{m:detect}

We first distinguish two questions about a computational resource.
Which sets of operations suffice to implement it? Which deletions
destroy it? In the first question one implementation is enough.
In the second question a single overlooked implementation can
invalidate the answer. In this section we specify a case where the
search for all implementations can be completed, although their
depth is initially unbounded.

\subsection{Inventories and the direction of the threshold}

Fix a finite set $E$ of resources. An inventory $S\subseteq E$
enables each instruction whose requirement is contained in $S$.
We allow several instructions with the same interpretation but
different requirements. The empty requirement makes an instruction
free. The cost of using an instruction many times is the same
inventory requirement as that of using it once. A restriction
of a set of instructions can be modeled by giving each instruction
a distinct resource. Requirements also allow for correlated
restrictions, in which one deletion takes out several instructions.

A property of an inventory is \emph{upward closed} if it persists
under enlargement. Such a property can be recorded by its frontier,
the antichain of inclusion-minimal enabling inventories. For
$\mathcal A\subseteq 2^E$ write $\min\mathcal A$ for its
inclusion-minimal members. Put
\[
 \mathcal A\vee\mathcal B=\min(\mathcal A\cup\mathcal B),
 \qquad
 \mathcal A\wedge\mathcal B=
 \min\{A\cup B:A\in\mathcal A,\ B\in\mathcal B\}.
\]
The empty antichain means impossible. The antichain containing
just $\varnothing$ means automatic. For upward properties these
two binary operations implement disjunction and conjunction. The
reason is that any successful inventory contains some minimal
successful subset, by finiteness. This rule for conjunction uses
the fact that resources are permissions that can be shared.

Let $\mathcal T$ be a collection of target operations of specified
arities on a fixed nonempty finite set $Q$. Here the implementation
of a target is a term using the named instructions, which are
given as tables over $Q$, together with the input variables.
An input may be repeated or ignored. Nullary instructions are
constants. This is an observational requirement on all input
tuples, including tuples with repeated coordinates. In a variant
with two distinguished encoded values one may instead impose
the required table only on tuples of these values. A target
returning an encoded value is required to give that value exactly
on the specified domain.

\begin{theorem}[Detection and removal]\label{m:removal}
For any finite such presentation and any finite target list one
can compute the frontier for simultaneous implementability, with
witness terms for all its members. For every starting inventory
$S$, the minimal deletions destroying simultaneous implementability
are the minimal transversals of the subfamily of frontier members
contained in $S$. Both statements hold for partially specified
targets.
\end{theorem}

\begin{proof}
For each input arity $k$ used by a target, work with all full
tables $Q^k\to Q$. Assign the frontier $\{\varnothing\}$ to the
projections and the empty frontier to other tables. For each
instruction $f$ of arity $a$ and requirement $R_f$, and each
tuple of tables $g_1,\ldots,g_a$, offer the table
$f(g_1,\ldots,g_a)$ the frontier
\[
 \{R_f\}\wedge\mathcal A(g_1)\wedge\cdots\wedge\mathcal A(g_a).
\]
For a constant the offer is just $\{R_f\}$. Combine all offers
and the old entry by $\vee$. Iterate in rounds. Each represented
upward set grows monotonically inside $2^E$. Hence finitely many
changes are possible. For example at most
$2^{|E|}|Q|^{|Q|^k}$ pairs of table and inventory can ever
enter the upward sets at this arity.

Every offer has a witness by composition of earlier witnesses.
Deleting a redundant support never loses a capability in any
larger inventory. Conversely induction on a term shows that its
table at stabilization has some recorded support contained in the
union of all requirements used in that term. These two assertions
prove the exactness of the fixed point. During the calculation one
can retain a witness for each minimal member, with pointers to
the earlier witnesses used in its construction.

Take the disjunction over all full tables satisfying any given
partial specification, then the conjunction over the target list.
This treats agreement on a partial domain only at the output.
Identifying intermediate tables on that domain without checking
the uses of intermediate values could give an incorrect closure.

Write $\mathcal A$ for the resulting frontier. After deleting
$D\subseteq S$, a witness survives precisely when some
$A\in\mathcal A$ satisfies $A\subseteq S$ and $A\cap D=\varnothing$.
Negating this condition gives exactly the transversal condition.
If the property has already failed, the sole minimal deletion is
empty. If the empty inventory suffices, no deletion can destroy
the property.
\end{proof}

The last operation is the usual dualization of monotone Boolean
functions \cite{mFK}. Neither the table count nor a frontier
size is required to be polynomial. With $k$ disjoint pairs of
resources and a target available via either resource in each pair,
requiring all $k$ targets gives $2^k$ incomparable minimal
inventories. Its minimal deletions are just the $k$ pairs. These
are sharp output counts, for instance by using $k$ distinct
constant targets on a $k$-element set with just the prescribed
nullary instructions.

\begin{example}[A hidden implementation]
On $\{0,1\}$ make negation free and let the three resources
enable AND, OR and NAND separately. For the simultaneous target
AND and OR the frontier consists of all three singletons, by
De Morgan's identities and negation of NAND. Without any of the
three, every term depends on at most one input, by induction.
Thus deletion of the two explicitly requested gates fails to
destroy even one of the targets. If negation now costs a fourth
resource, the frontier consists of the NAND singleton, the pair
AND and OR, and each of AND and OR paired with negation.
To verify completeness, a lone AND computes only conjunctions
of nonempty sets of inputs, a lone OR only disjunctions, and
negation alone still has unary dependence. NAND supplies negation
by identification. This determines the whole diagram including
the deletion thresholds.
\end{example}

\subsection{From a detected operation to a complexity statement}

The preceding theorem detects term operations under a particular
wiring discipline. For a fixed library, a detected term has
constant size relative to any later instance. This fact has two
different uses depending on the input model. For circuits, replace
each gate by a copy of its witness circuit and wire the preceding
outputs into the input ports. This gives a linear increase in
size for a fixed finite target list. For tree inputs, a witness
using the same argument twice could double a subtree at every
level. Linear size then needs a separate argument, for instance
a witness with no argument repeated. Likewise, if each source
instruction must be used at a particular site, an abstract table
identity does not provide transport to that site.

Here is the precise transfer rule we shall use. Let $P_S$ be
the decision problem presented at inventory $S$. Suppose a
benchmark $B$ is complete for a class $\mathcal C$ under
polynomial-time many-one reductions. Suppose each minimal
inventory in an enabling frontier admits a polynomial-time map
sending both answers of $B$ correctly to $P_S$, and that each
inclusion of inventories allows the smaller problem to be
embedded in the larger one in polynomial time. Then every
inventory above the frontier is $\mathcal C$-hard. This follows
by composing the two maps. If in addition an algorithm in
$\mathcal C$ is available on the inventory in question, the
classification there is completeness. For promise problems
all maps must preserve the stated promises on the required
domain. The dual upper-bound argument propagates an algorithm
downward by composing with the inclusion map when the class is
closed under such preprocessing.

In particular, a removal theorem for terms states what happens
to those terms. To identify its boundary with a boundary of
complexity classifications we need upper bounds on the residual
systems. Nor does an upper bound in a smaller named class
establish that two classes are distinct. The next two models
avoid these ambiguities by first asking for a numerical minimum
over \emph{all} implementations of a specified kind. The property
that this minimum exceeds a fixed budget is upward closed.
It too has a frontier and minimal deletions, with the same
transversal formula.

\section{One machine for several sets of experiments}\label{m:shared}

Suppose two problems use overlapping instruction sets. Running
their optimal machines side by side gives one possible solution
when the instructions coincide. Allowing different instructions
in each problem poses another question. Which states can be
reused if the operating mode is never supplied as an input?
Even minimizing each mode first can conceal which states must
be split in a common implementation.

\subsection{Local quotients}

A mode $i$ specifies a set of named preparations, operations
of fixed positive arities and Boolean tests. A preparation
is a nullary operation. Each name has a fixed role and arity
wherever it occurs. All finite ground terms on the mode's
alphabet are legal, and an experiment consists of a term with
one test applied to its value. The behavior specifies the answer
to every such experiment. A deterministic machine gives a
state to each preparation, a total function of child states
to each operation, and a Boolean function on states to each test.
A \emph{common} machine uses one such interpretation of each
name across all the selected modes. The joint cost is its least
positive number of states, or infinity if no finite realization
exists. In particular a conflicting specification has infinite
cost.

In a single mode identify terms when every one-hole context
followed by a test gives them equal answers. A context can be
just a hole, and its other subtrees are legal ground terms. If
corresponding arguments of an operation are equivalent, replace
them one at a time inside any outer context. This proves that
equivalence is a congruence. Its classes form the canonical
reachable state set $Q_i$, with induced operations and tests.
Any realizing machine maps from its reachable part onto $Q_i$,
since two terms giving the same state agree in all contexts.
The quotient attains this bound. When there are no ground
terms, take $Q_i$ empty and allow the implementing machine one
dummy state.

After a deletion first close the retained preparations under the
retained operations in the old machine. Then identify values
that no retained context distinguishes. This gives the canonical
quotient of the smaller problem. Indeed the map sends each
retained term to its new class and its kernel is exactly the
specified equivalence. Applying the argument twice along a chain
gives the same map on surviving term names as direct restriction.
This is the syntactic algebra construction for trees
\cite{mTATA}. For an explicit finite table it is effective.
Partition reachable states by their test vectors. Refine by
the current classes of the results of every one-step operation
with fixed reachable siblings, in each possible hole position.
After $j$ rounds the partition tests contexts of hole depth
at most $j$, by induction. At stability the partition tests
every finite depth.

Both operations in this minimization can be necessary at once.
Take three preparations for three distinct states and two tests
with answer vectors $(0,0),(0,1),(1,0)$ on these states.
There are no positive-arity operations. Removing the third
preparation and the second test loses one reachable state and
identifies the other two. An operation deletion alone can also
lose distinctions. A test separating two states after one
permutation need not separate them before that permutation.

\subsection{An exact cover condition}

Use a disjoint union of the $Q_i$, retaining a mode label on
each member. Each operation $f$ induces a local operation $f_i$
in modes admitting it. We give a version of the closed cover
criterion familiar from minimization of incompletely specified
machines \cite{mGupta}.

\begin{theorem}[Shared implementation]\label{m:cover}
There is a common machine on $b\ge1$ states if and only if
$b$ subsets $C_1,\ldots,C_b$ of the disjoint union, allowed
to overlap or be empty, satisfy the following requirements.
\begin{enumerate}
\item They cover the union. For any given test, all members
of $C_j$ in modes admitting that test must agree on its answer.
\item For each operation $f$ and tuple of indices
$j_1,\ldots,j_a$ there is a single index $l$ such that in
every mode $i$ admitting $f$,
\[
 f_i(C_{j_1}\cap Q_i,\ldots,C_{j_a}\cap Q_i)\subseteq C_l.
\]
The expression on the left is the image of the Cartesian
product. For a preparation it means the singleton of its local
value.
\end{enumerate}
A feasible cover descends to a feasible cover under arbitrary
deletions of instructions and modes.
\end{theorem}

\begin{proof}
Given a common machine, place a class in $C_j$ whenever some
term in the class reaches common state $j$. This covers the union
and ensures test compatibility. For a tuple in any one mode,
the witnessing terms for its entries can be chosen independently
and composed. The common transition supplies the same output
index in all modes. This proves necessity.

Conversely choose one admissible output index for each operation
and tuple, and use these as the common transitions. Set test
values as specified by the first condition and arbitrarily on
unconstrained entries. Induction on a term shows that its local
class belongs to the set indexed by its common state. Test
compatibility therefore proves correctness.

To descend, drop the omitted modes and in each remaining mode
intersect the sets with the retained reachable part and take
their images under the new quotient. Local test values are
well defined on the new classes. For each tuple in the new sets
choose representatives in the indicated old sets. Their local
operation gives a retained reachable value, and its image is
the required new result. Thus the old index choices still work.
\end{proof}

The overlaps matter. Let two modes share preparations $a,b$.
The first has just a constant-zero private test and the second
has a private test distinguishing the two preparations. There
are no other operations. A common machine needs two states,
and the unique class of the first mode must belong to both
sets since the two preparation outputs are forced apart in
the second mode. Requiring a partition would exclude every
solution.

\subsection{Three decision thresholds}

The following results concern the decision problem with a
finite input list of modes presented by explicit finite machines,
including all tables in each mode. The question is whether the
joint cost is at most $b$. The tests are called private if a
test name occurs in only one mode.

\begin{theorem}\label{m:budget}
The joint cost test admits the following classifications under
polynomial-time many-one reductions.
\begin{enumerate}
\item For bounded arity and unary $b$ it is $\mathsf{NP}$-complete,
already at $b=3$ with one state per mode.
\item With a common preparation, a shared unary alphabet, no
other operations, private tests and binary $b$, it is
$\mathsf{PSPACE}$-complete.
\item Allowing also one shared binary operation in the second
case gives an $\mathsf{EXPTIME}$-complete problem.
\end{enumerate}
\end{theorem}

\begin{proof}
For the first upper bound guess the common tables. Their sizes
are polynomial for unary $b$ and bounded arity. In each mode
close pairs of local and proposed common states under the
available instructions. Compare all applicable tests at all
reachable pairs. These pairs are exactly the pairs reached by
the same term, which proves the check correct. Equivalently
one can use Theorem~\ref{m:cover} after local minimization.

For the lower bound use the classical NP-completeness of
three-colorability \cite{mGJS}. Give each vertex a named
preparation and each edge a named test. For each endpoint of
an edge make a mode allowing just that preparation and that
edge test. Demand opposite answers at its two ends. The
preparation values are colors, and endpoint colors must differ.
Conversely assign the tests independently on the two endpoint
colors and arbitrarily elsewhere. Thus for nonempty graphs the
joint cost equals the chromatic number, with isolated vertices
harmless. A partial collection of modes retains the constraint
of precisely those edges with both endpoints present.

For the other two parts the cost is the size of the reachable
part of the product of the canonical machines. Indeed all terms
are common. Different product tuples are separated in some
coordinate by a context and a private test. Every sibling in
that context is a common term, so this distinction is forced
on any implementation. Conversely the product works, since
each test can use its designated coordinate. The product can
be exponentially larger than any factor. For $k$ bits start
at zero, supply unary instructions setting a named bit to a
given value, and give each mode a test of its own bit. Each
local machine has two states but the product needs $2^k$.

For unary operations enumerate product tuples and count those
reachable in the directed graph of transitions. A tuple and
the count have polynomial bit lengths. For reachability with
path length at most $2^j$ try every possible midpoint recursively
with bound $2^{j-1}$ for both halves. For $j=0$ check equality
or an edge. Use $j$ the ceiling of the binary logarithm of the
product size, since a shortest path is simple. The recursion
uses polynomial space. With a binary operation close the product
explicitly by marking all preparation values and repeatedly
marking results on marked arguments. There are at most exponentially
many states, with at most their square many argument pairs
per operation in each round. This takes exponential time.

For hardness we recall the two intersection problems that
supply the inputs. For words, nonemptiness of the intersection
of polynomially many deterministic finite automata can encode
any polynomial-space computation. Write the successive configurations
of a fixed space-bounded decider in equal-length blocks with
delimiters and a single head-state symbol. A format checker
verifies lengths, a unique head in each block, the specified
initial block, a final accepting state and absence of internal
halting blocks. For each tape position another automaton
remembers its previous block's three neighboring symbols to
check the current symbol by the local rule, while gathering the
next neighborhood. Use boundary sentinels and counters through
the polynomial block length. All checks use polynomially
many states. Their joint acceptance is exactly a valid accepting
history.

For trees use the characterization of exponential time by
alternating polynomial space \cite{mCKS}, with halting machines,
two choices per nonhalting state and polynomial tape length.
We give the format explicitly to control the alphabet in the
tree intersection problem \cite{mVeanes}. Each configuration
is a chain of unary tape symbols with one head-state marker.
At its lower end place the single nullary symbol for acceptance,
a unary marker selecting a successor at an existential step, or
the single ordered binary operation for a universal step.
Children below the marker or constructor are complete successor
blocks. A deterministic bottom-up format automaton verifies
length, head uniqueness and consistency of the branch type
with the state. Only complete blocks may be children at a
branch, and the root must be complete. A further automaton
recomputes agreement with the initial word within each block
and requires this flag at the root. For each position a checker
stores the child symbol at that position, or both child symbols
at a binary operation. As it reads the current chain it collects
the current three-symbol neighborhood. At the block boundary
it checks the required successor symbol or symbols for the
indicated moves and exports the current symbol. A leaf requires
no successor check. Failure propagates to the root. Polynomial
position counters and a constant amount of symbol data suffice.
A tree passes exactly if it witnesses acceptance. Both constructions
also give hardness for emptiness since the relevant deterministic
classes are closed under complement.

We now convert emptiness to a state budget. Let the input have
$s\ge1$ automata of sizes $n_i$, complete with rejecting sinks
where needed. Set $B=\prod_i n_i$ and choose a positive integer
$l$ of polynomial size with $2^l>2B+1$. Make $l$ distinct
modes simulating each automaton. Introduce a shared unary
commit instruction and shared unary writes addressed to a
particular mode and bit value. Before commitment every mode
simulates its automaton and ignores writes. At commitment an
accepting state becomes a live writable zero bit, and any
other state becomes dead. Writes update only the addressed
live bit. Further commitments and old unary operations preserve
committed states. The private test asks whether the mode holds
a live one. In the tree case, a binary operation on uncommitted
arguments performs the old operation. If either argument is
committed it returns dead. Every term has synchronized phase
across all modes, with dead counted as committed, by induction
on the term. Thus the latter rule produces just the all-dead
tuple.

With a common accepting word or tree, commitment and writes
yield $2^{ls}$ distinguishable tuples. Without one, there
are at most $B$ uncommitted tuples and each of at most $B$
sources of commitment permits at most $2^{l(s-1)}$ subsequent
bit patterns. Including the possible extra all-dead tuple gives
\[
 B+B2^{l(s-1)}+1\le(2B+1)2^{l(s-1)}<2^{ls}.
\]
This upper bound uses the product before minimization and so
also bounds the joint cost. The budget $2^{ls}-1$ is therefore
met exactly for emptiness. All new tables and the binary
budget have polynomial descriptions.
\end{proof}

The same construction works simultaneously on any nonempty
subset of source automata, retaining the full group of $l$
modes for each retained automaton. Use the original $B$ as
an upper bound and replace $s$ in the budget by the number
retained. Writes to omitted modes become identities. Thus
this conversion respects an entire family of restrictions.

\subsection{When the list of experiments is enumerated}

Allow a countable effective dictionary of instructions, with
computably known arities, and an index enumerating required
answers on finite ground experiments. This is a sample problem.
There need be no effective procedure giving an answer on
experiments outside the sample. Implementing a dictionary
means choosing a table for each name, with no computability
requirement on the sequence of tables.

\begin{theorem}\label{m:infty}
For each fixed $b\ge1$, consistency with $b$ states is
$\Pi^0_1$-complete. Existence of a finite state bound is
$\Sigma^0_2$-complete. Both lower bounds hold for consistent
samples using only preparations and tests.
\end{theorem}

\begin{proof}
Every finite prefix is decidable by finite table search on the
names used. If every prefix has a realization, so does the whole
list. Indeed consider assignments to the first $n$ names
satisfying all requirements issued through step $n$ using only
those names. These assignments form a finitely branching tree
under restriction, with nonempty levels. Following a child
with unbounded remaining height at every step gives an infinite
branch. Every requirement eventually occurs with all its names,
proving the assertion. This gives the universal upper bound
for fixed $b$ and the existential-universal upper bound when
the budget may vary.

Use the graph construction of Theorem~\ref{m:budget} as a
sample of test answers on preparations. For fixed $b$ emit the
requirements of a clique on $b+1$ vertices just when a designated
machine halts. This gives nonhalting hardness with no contradictory
answers.

For the other lower bound start from $\exists j\,\forall k\,
R(e,j,k)$ with computable $R$. At stage $s$ enumerate the least
$j\le s$ passing all tests through $k=s$, or $s+1$ if none passes.
With a witness these outputs eventually stabilize at the least
witness. Without one they tend to infinity, since each finite
initial segment of candidates is eventually disqualified.
Consequently the range is finite exactly in the first case.
For each step count $t$ create a separate clique with one more
vertex than the number of distinct completed outputs through
the first $t$ computation steps of this enumerator. Taking steps
instead of stages makes the edge relation polynomial-time
decidable when $t$ is written in unary, by bounded simulation.
The disjoint union has a finite coloring precisely for finite
range. Each edge test is independent and uses opposite answers
on its endpoints. This completes the reduction.
\end{proof}

\section{The machine spectrum over all coefficient rings in a family}\label{m:arithmetic}

We now change the measurements. The tests give scalar values,
and we require the interpretations of specified instructions
to be multilinear. This condition permits one finite computation
to answer infinitely many minimization questions, including
a question about implementations with no imposed linearity.
We also obtain a converse describing every possible joint
diagram as instructions and coefficients vary.

\subsection{Experiments and costs}

Start with a finite library of integer tensors. Each preparation
gives a vector in $\mathbb Z^n$, each positive-arity operation
is a multilinear map to $\mathbb Z^n$ from a fixed number of
copies of this module, and each readout is an integer linear
functional. A zero preparation is always available. Ground terms
and contexts have the meaning of the preceding section with
readouts in place of Boolean tests. Optionally we include a
distinguished, freely available addition operation. It is
interpreted as ordinary vector addition and is treated separately
from the multilinear maps.

Use the same resource set convention as in
Section~\ref{m:detect}. For any inventory $S$ consider all
experiments enabled by $S$, over any ring
\[
 R\in\{\mathbb Z,\mathbb Q\}\cup
 \{\mathbb Z/m\mathbb Z:m\ge2\}.
\]
To run the given library over $R$ apply the natural ring map to
all its coefficients. Its \emph{free dimension} over $R$ is
the least $b\ge0$ for which another library over $R^b$ gives
the same answers to every legal ground experiment. The simulator
has the same names and arities and must respect the specified
linear, multilinear and addition types. It need not use the
original tables. In the additive interface over a finite ring
we also ask for the least state count among arbitrary deterministic
implementations, with no restriction on the encoding or on
any of their operations, including addition. In either case
the state of a subtree is computed solely from its root operation
and its child states.

The relevant invariant is an integral pairing between reachable
values and contexts. The field version of this construction
belongs to the Hankel theory of multiplicity tree automata
\cite{mKMW}. We will need the integer lattices themselves, since
taking rational spans first can erase every exceptional prime.

\begin{theorem}[Machine spectrum representation]\label{m:spectrum}
For each $S$ a finite calculation produces a list of positive
integers
\[
 h_1(S)\mid h_2(S)\mid\cdots\mid h_{r(S)}(S),
\]
possibly empty. The following formulas describe the same
library under every indicated coefficient change.
\begin{enumerate}
\item The least free dimensions over $\mathbb Z$ and $\mathbb Q$
are both $r(S)$. Over $\mathbb Z/m\mathbb Z$ the least free
dimension is
\[
 d_m(S)=\#\{i:m\nmid h_i(S)\}
       =\max_{p^a\parallel m}\#\{i:v_p(h_i(S))<a\}.
\]
Here $p^a\parallel m$ denotes an exact prime power divisor
with $a\ge1$, and $v_p$ is the prime valuation.
\item With addition, the least deterministic state count modulo
$m$, even allowing arbitrary local transition functions, is
\[
 N_m(S)=\prod_{i=1}^{r(S)}
                \frac{m}{\gcd(m,h_i(S))}.
\]
\item For each ring there is a canonical reachable module
modulo equality of observations. Minimizing after a deletion
gives the same module with its instructions as minimizing the
restricted behavior directly. These identifications compose
along every chain of deletions.
\end{enumerate}
\end{theorem}

\subsection{The finite pairing}

Fix the inventory, temporarily omitting it from notation.
Let $L\subseteq\mathbb Z^n$ be the subgroup spanned by
all ground values. To compute it start with the subgroup of
preparation vectors. At each step adjoin the outputs of each
multilinear operation on all tuples of current basis vectors
of the proper arity. Replace the resulting generating list by
an integer basis. When no enlargement occurs, stop. Integer
lattice operations here can be performed by Smith reduction
\cite{mStanley}. The chain stabilizes because every subgroup
of $\mathbb Z^n$ is finitely generated. Indeed a finite generating
list of the union occurs at some finite stage. Multilinearity
expands every adjoined vector as a linear combination of ground
values. Conversely the stable subgroup contains every ground
value by induction. Addition does not enlarge this subgroup.

For each context take its coefficient as a functional of the
hole vector. A one-hole context is linear without addition and
affine with addition. In the affine case the coefficient means
the linear part, obtained by subtracting the value with zero
in the hole. Let $D\subseteq(\mathbb Z^n)^*$ be the subgroup
spanned by these coefficients. To compute it, begin with the
readouts. Pull each current basis functional back through every
input position of each multilinear operation, filling the
other arguments with basis vectors of $L$. Adjoin the resulting
functionals and repeat until stable. Along a path through
addition the coefficient is unchanged. All generated
functionals belong to the indicated span by expanding the
siblings linearly and pulling genuine context coefficients back
through the corresponding operation. Conversely, following the
path from readout to hole and expanding each actual sibling
in the basis of $L$ proves that the stable lattice contains
every context coefficient. Termination again follows from
finite generation.

Take a basis $(d_j)$ of $D$ and a basis $(u_i)$ of $L$ and form
\[
 H_{ji}=d_j(u_i).
\]
Its positive Smith entries in divisibility order are the $h_i$.
All choices of the two bases give the same entries by unimodular
equivalence. If there are no readouts, the matrix has zero rows
and the list is empty. This algorithm imposes no polynomial
bound on the integer entries encountered or on the number
of iterations.

\subsection{Why the pairing measures arbitrary realizations}

For any one of the rings $R$ in the theorem, take the span $L_R$
of the ground values in the actual ambient module $R^n$.
Quotient it by the submodule on which every context coefficient
vanishes. Call the quotient $M_R$. We verify both that it
carries the operations and that it is forced by the behavior.

First consider a change in one argument by an element of this
submodule, with all siblings actual ground values. Applying an
outer context to the result is the same as testing the changed
argument in the composite context. Thus the change is invisible.
Multilinearity in the siblings extends the statement to all
siblings in $L_R$. Change the arguments one at a time to show
well-definedness on the quotient. Ordinary addition descends
directly, and every readout descends since it is one of the
tests. This gives a realization on $M_R$ as a module, which
need not be free.

To see that every realization induces the same module, use
the free module on formal names of ground terms. Map these
names to the values of the terms in the realization, then to
its quotient by unobservable differences. A finite linear
combination $\sum_i c_i[t_i]$ lies in the kernel precisely when
\[
 \sum_i c_i\bigl(C[t_i]-C[0]\bigr)=0
                  \quad\text{for every context }C.
\]
Here $C[t]$ denotes the observed scalar and $0$ is the designated
zero preparation. In the additive interface a realization must
interpret that preparation by zero, as in the given typed
library. Even if one allows a different vector under this
name, the ground experiments force it to be invisible. Indeed
in the additive interface $C[0+0]=C[0]$ forces its coefficient
in each context to vanish, and without addition all contexts
are linear and $C[0]=0$. Thus the kernel is specified by the
answers alone. The resulting isomorphism respects operations
because it respects term names and these span the modules.
The same argument on retained names proves the compatibility
under restriction asserted in Theorem~\ref{m:spectrum}. In
particular the map along a chain on surviving combinations
agrees with the direct map, even if many more combinations
become unobservable.

Each integer generating list for values or coefficients maps
to a spanning list after the coefficient change. In one direction
every fixed tree or context evaluation commutes with change of
coefficients. In the other, each original generator is an
integer combination of these evaluations. The lists can acquire
relations. Nevertheless $M_R$ is precisely the image of the
matrix $H$ over $R$. Indeed the columns give all generators
tested on a spanning list of coefficients, and vanishing on
that list is equivalent to vanishing on all contexts.
In particular taking the image must be done \emph{after}
the coefficient change. The lattice $2\mathbb Z$ illustrates
this point. Abstract reduction by twice this lattice has two
elements, whereas the matrix $(2)$ has zero image modulo two.

\subsection{Free dimension and unrestricted encodings}

Over $\mathbb Z$ the image of $H$ is free of rank $r$, and
over $\mathbb Q$ it has dimension $r$. Over $R=\mathbb Z/m\mathbb Z$
the Smith reduction still has invertible row and column
transformations, so the image is isomorphic to
$\bigoplus_i h_iR$. On a prime power component $\mathbb Z/p^a\mathbb Z$
the nonzero ideals in that sum are cyclic, and each gives a
one-dimensional space over $\mathbb F_p$ upon quotienting that
ideal by $p$ times itself. Thus the minimum number of generators
on that component is the number of nonzero summands there.
By the Chinese remainder theorem the minimum for the whole
module is the maximum of these numbers. Projecting to a
component gives the lower bound, and padding lists with zeros
and assembling generators coordinatewise gives the upper bound.
For each component the surviving indices form an initial
segment by divisibility. The size of their union is their
maximum size, and the union consists precisely of the indices
with $m\nmid h_i$.

Every submodule of $R^b$ is generated by at most $b$ elements
for each ring here. For residue rings lift the submodule to
its preimage in $\mathbb Z^b$, take a basis and reduce.
Over the integers or rationals this is the usual rank bound.
Quotients preserve the generating bound. Every realization
on $R^b$ therefore bounds the number of generators of $M_R$
by $b$ from above. Conversely take a surjection
$\pi:R^b\to M_R$ for $b$ equal to that number. Lift the
preparations, using zero for the designated zero. For each
multilinear operation choose preimages of its outputs on
tuples of images of standard basis vectors and extend
multilinearly on $R^b$. Use ordinary addition when present
and pull back the readouts by $\pi$. The map $\pi$ intertwines
all instructions. Hence this is a free realization of the stated
dimension, even when no module section of $\pi$ exists.

Finally with addition and finite $R$ every element of $L_R$
is a ground value, by representing all coefficients by nonnegative
integers and using repeated addition and the zero preparation.
Every two distinct quotient elements have term representatives
and a separating context. Any deterministic implementation
merging those representatives must give the same answer in
that context by induction along its hole path, independently
of the chosen transition functions. The module realization
itself attains the resulting lower bound. Counting the elements
of each ideal $h_iR$ proves the product formula and completes
the proof of Theorem~\ref{m:spectrum}.

Without addition the cardinality assertion can fail. Over
$\mathbb F_2$ take the zero preparation and the two standard
basis vectors, with both coordinate readouts and no further
operations. Only three values occur. The quotient of the span
has four values but the least deterministic count is three.
The free dimension is two in either interface.

\subsection{An inverse theorem for the entire diagram}

The forward calculation imposes consistency conditions across
infinitely many moduli at once. We now show that those conditions
are sufficient, even using only preparations and readouts together
with optional addition.

\begin{theorem}[Simultaneous realization]\label{m:inverse}
On a fixed finite resource set prescribe finite nonnegative
integers $r(S)$ and $d_{p^a}(S)$ for all inventories, primes
$p$ and integers $a\ge1$. They are exactly the integral and
prime power free dimensions of one finite library if and only
if all the following hold.
\begin{enumerate}
\item $r$ is nondecreasing under inventory inclusion.
\item $d_{p^a}(S)$ is nondecreasing in $S$ and in $a$, is at
most $r(S)$, and eventually equals $r(S)$ for each $S,p$.
\item Outside a finite set of primes, $d_p(S)=r(S)$ for every
inventory.
\end{enumerate}
Composite dimensions must be the maxima in
Theorem~\ref{m:spectrum}. In the additive interface the forced
deterministic counts satisfy
\[
 \log_p N_{p^a}(S)=\sum_{j=1}^a d_{p^j}(S),\qquad
 N_m(S)=\prod_{p^a\parallel m} N_{p^a}(S).
\]
The realizing library can be computed from a finite presentation
of the exceptions and breakpoints.
\end{theorem}

\begin{proof}
Restriction cannot increase the cost since the larger realization
still works on all remaining experiments. A free realization
modulo $p^{a+1}$ reduces to one modulo $p^a$. Eventual equality,
the finite set of exceptional primes and the upper bound by
$r$ follow from the finite Smith lists and the finiteness of
the inventory set. A given factor with valuation $v$ contributes
$\max(0,a-v)$ to the logarithm, which is exactly its number
of appearances in the sum on the right. The product rule follows
from the Chinese remainder theorem.

For sufficiency take a basis $e_i$ of an ambient lattice of rank
$r(E)$. For $1\le i\le r(S)$ put
\[
 a_{S,i}(p)=\min\{a\ge1:d_{p^a}(S)\ge i\},\qquad
 c_{S,i}=\prod_p p^{a_{S,i}(p)-1}.
\]
The minima exist and each product has finite support. Include
a preparation of $c_{S,i}e_i$ requiring exactly $S$. Give all
coordinate readouts and zero freely. Include addition freely
if desired. At inventory $T$, the enabled preparations on
axis $i$ generate $c_{T,i}\mathbb Z e_i$ for $i\le r(T)$.
Indeed $c_{T,i}$ occurs and divides every enabled coefficient
on that axis by monotonicity. No other axes occur. The active
coefficients are in divisibility order as $i$ increases. The
pairing against the coordinate readouts therefore has exactly
these Smith entries and gives the prescribed dimensions.
\end{proof}

\begin{example}[Two distinct deletion diagrams]\label{m:two}
Use two resources $a,b$ and one axis. Make $6$ available
for free, add a preparation of $2$ at $\{a\}$ and of $3$ at
$\{b\}$. Use the identity readout and addition. The Smith
entries for $\varnothing,\{a\},\{b\},\{a,b\}$ are respectively
$6,2,3,1$. The integral dimension never changes. Modulo two
the resource $b$ alone is needed to get a nonzero observation.
Modulo three the corresponding resource is $a$. Modulo six
either suffices for a nonzero observation, but both are needed
for a full six-state cost. Indeed the deterministic counts are
$1,3,2,6$. Thus the least free dimension at a composite modulus
and the least number of deterministic states can have different
minimal supports even for a single coordinate.
\end{example}

\begin{corollary}[Frontiers at different primes]\label{m:frontiers}
For each of finitely many designated primes $p$ prescribe
arbitrarily an antichain $\mathcal A_p\subseteq 2^E$. One
integral library of dimension one at every inventory can have
precisely $\mathcal A_p$ as the frontier for a nonzero
observation modulo $p$, simultaneously for all designated primes.
For their squarefree product $m>1$, the frontier for a nonzero
observation is $\bigvee_{p\mid m}\mathcal A_p$, while the
frontier for deterministic cost $m$ with addition is
$\bigwedge_{p\mid m}\mathcal A_p$.
\end{corollary}

\begin{proof}
Prescribe $r=1$ everywhere and $d_p$ equal to the indicator of
the upward closure of $\mathcal A_p$ at designated primes.
Prescribe one at every remaining prime power, including higher
powers of the designated primes. These data satisfy
Theorem~\ref{m:inverse}. Zero free dimension is equivalent to
all observations vanishing, by the zero-dimensional realization.
The maximum and product formulas now give the two operations
on frontiers. The deletion description follows from the
transversal argument of Theorem~\ref{m:removal}.
\end{proof}

This is an exact realization of numerical phase diagrams.
The resource labels in the construction are part of the
presentation. Recovering a presentation from an unrelated
problem, or compiling named operations from one interface to
another, requires more information than the numerical diagrams.
For instance exchanging the names of two freely available
preparations can change the answer to a named experiment
without changing any of the state costs.

\section{A library can hide both quantifiers}\label{a:bool}

Consider a full binary tree of depth $h$ with an explicit circuit
$C(z)$ at the leaves, where $z$ is the path of $h$ bits. A word
$f_1\cdots f_h$ over a fixed library of binary Boolean tables
specifies the computation from the root down. Every vertex at
depth $j-1$ uses $f_j$, with the zero child first. The decision
problem asks if the root is one. Only the word and circuit are
printed. Depth zero is permitted. Functional completeness
\cite{aPost} concerns unrestricted substitution. Here whole
levels must agree and the leaf string \cite{aLeaf} must retain
a short description.

\begin{theorem}\label{a:binary}
The following ordered cases classify all libraries for this input.
Completeness uses polynomial-time many-one reductions.
\begin{enumerate}
\item If every table has at most one essential input, evaluation
is in $\mathsf P$.
\item If all tables are affine over $\mathbb F_2$ and some table
has two essential inputs, evaluation is $\oplus\mathsf P$-complete.
\item With only OR, constants and uncomplemented projections,
including OR, evaluation is $\mathsf{NP}$-complete.
\item With AND in place of OR it is $\mathsf{coNP}$-complete.
\item Every remaining library gives $\mathsf{PSPACE}$-complete
evaluation.
\end{enumerate}
These are structural cases. No separation of classes is assumed.
\end{theorem}

\begin{proof}
In the first case follow the selected child, accumulating
complements, until a constant or leaf is reached. In the second
write $f_j(u,v)=c_j+a_ju+b_jv$. Each node contributes its constant,
or its leaf value, multiplied by the edge coefficients on its
path. Guess a length and path with unique padding, check that
all edge coefficients are one and accept for a nonzero
contribution. The parity of accepting guesses is the root.
A table with both inputs essential here is XOR or its complement.
Repeat it to take the parity of the accepting strings of a
polynomial-time predicate. For complemented XOR flip the all-zero
leaf to cancel the odd number of internal constants in positive
depth. A dummy bit forced to zero ensures positive depth.
With OR guess a permitted path leading to one. A projection
forces a branch and a constant stops the path. For AND use the
same argument for a zero. Repeating each gate implements the
respective quantification over all paths. Depth-first recursion
gives the general space upper bound.

For the remaining hardness compile quantified circuit truth
\cite{aAB}. A block of levels implements a binary operation if
its leaves can be annotated by constants or either formal input.
Concatenate blocks using nonconstant primitive tables. Propagate a
constant demand down the remaining suffix by choosing a preimage
pair at each table. Otherwise use the path bits within the block
to select the simulated child or impose a constant demand.
A circuit on the whole path performs these updates, records
the selected quantified bits and evaluates the original matrix
unless a constant was demanded. This costs polynomial size.

Nonlinearity over $\mathbb F_2$ means an odd number of ones by
the algebraic normal form. Besides AND and OR this leaves six
tables. NAND, written $N$, gives
\[
 N(N(x,y),N(x,y))=x\wedge y,\qquad
 N(N(x,x),N(y,y))=x\vee y .
\]
Dualizing gives NOR. For $f(x,y)=x\wedge\neg y$,
$f(x,0)$ and $f(1,y)$ give identity and negation in one level,
so $f(f(x,0),f(1,y))=x\wedge y$. Negate inputs and output
to implement OR. Reversing children and dualizing the operations
and annotations handles the remaining tables. If the only
nonlinear gates are AND or OR, having both suffices. With just
one present the remaining cases have a complemented projection
or a two-input affine gate. Either gives a negation by a section.
De Morgan duality supplies the missing gate in whole levels.
\end{proof}

Let $H$ be the six nonlinear nonmonotone tables and $J$ the two
complemented projections, XOR and complemented XOR. The minimal
libraries implementing both quantifiers are exactly
\[
 \{f\}\ (f\in H),\qquad
 \{\wedge,\vee\},\qquad
 \{f,j\}\ (f\in\{\wedge,\vee\},\ j\in J).
\]
Indeed every proper subset falls into one of the first four
cases. Every annotated block in those cases has respectively
unary dependence at most, affine dependence, a disjunction or
a conjunction, allowing constants throughout. These invariants
follow by induction and each excludes at least one target.
Thus to remove the pair one must hit every displayed set
contained in the inventory. This is exact even if the complexity
classes coincide.

\section{One more observation changes prediction}\label{p:peer}

The preceding observation problems ask which unknown functions
can consistently be chosen. A different experiment supplies labels
of a fixed language and asks for the missing label. The observer
can choose which labels to read, and can adapt to their values.
We prove a threshold with no bound on how many observers may
use the same label.

Write $A(x)\in\{-1,1\}$ for the sign of a language, using $-1$
for membership so that products implement parity. A deterministic
predictor on $x$ of length $n$ may query other inputs of length
$n$. It returns a sign or $0$ for abstention. Its excess is
\[
 E_n=\sum_{|x|=n} A(x)\,\operatorname{pred}^{A}(x).
\]
This is the number correct minus the number wrong. The absolute
value permits reversing every prediction. Unlike exact
autoreducibility \cite{aAuto}, the measure allows errors,
abstention and input-dependent decisions about when to speak.

\begin{theorem}\label{p:cut}
Fix an integer $d\ge3$. Let $g(n)$ be a positive integer function
tending to infinity, at most $n$ for $n\ge1$, computable on unary
input in polynomial time and quadratic space. Set
\[
 t(n)=\max\left(2,\left\lfloor
   \frac{\log_2\log_2\max(g(n),4)}{10}\right\rfloor\right).
\]
Choose $b$ either a constant integer at least two or the function
$t$. There is a language $A$ in deterministic space $O(n^d)$,
complete for $\mathsf{PSPACE}$ under polynomial-time parallel
parity reductions, with the following properties.
\begin{enumerate}
\item For every fixed deterministic $o(n^d)$-space predictor
using at most $b-2$ peer queries, $|E_n|\le g(n)$ for all
sufficiently large $n$. This holds simultaneously for all advice
strings of at most $t$ bits for that program.
\item With $b-1$ queries a uniform predictor makes no errors and
answers on a fraction tending to one. It uses linear space for
fixed $b$ and at most quadratic space for variable $b$.
\end{enumerate}
Space and query bounds in the first assertion may be imposed on
all transcripts. Equivalently for the construction, invalid
branches of a truncated simulation return abstention.
\end{theorem}

For the variable choice every fixed query bound eventually falls
on the first side. The bound concerns a signed sum, not the
number of answers that can be correct on some chosen subset.
For an error-free predictor, however, excess equals coverage
in absolute numbers. Thus on that restricted task the theorem
compares at most $g(n)$ answers with almost $2^n$ answers.

\subsection{Balancing with unrestricted reuse}

The combinatorial step needs sparsity on induced subsets. A
bound on the total number of times a variable occurs would not
be available. For instance every input except one could ask
the same first question.

\begin{lemma}\label{p:balance}
Let $R$ lists of terms in variables taking signs represent integer
polynomials. A term has nonempty squarefree support of size at most
$h$ and weight of absolute value at most $W$. Suppose that for
every subset $S$ of variables at most $D|S|$ listed terms across
all lists have support contained in $S$, counting repetitions.
For positive integer parameters there is a signing with every
polynomial bounded in absolute value by
\[
 B(2B+1)^R,\qquad B=2hDW .
\]
\end{lemma}

\begin{proof}
Initially all variables are active. On the active variables keep
only terms entirely active. Remove simultaneously the variables
incident with at most $2hD$ remaining terms. At least half the
variables qualify, by summing incidences. Repeat to exhaustion.
Call each set removed a layer. In a layer join two vertices
when they occur together in a term active at the start of that
layer. The maximum degree is at most $\Delta=2h^2D$. Choose a
proper finite coloring within each layer.

Visit layers in reverse removal order and within each layer
visit colors in order. Assign a term to its last variable in
this order. This is unambiguous even before ordering vertices
within a color. Indeed the last variables are in the earliest
removed layer meeting the term, when it was still active, so
any two of them have distinct colors. Each variable owns at
most $2hD$ terms. When a color is reached, substitute the signs
already chosen into its owned terms, leaving their owners
unevaluated. Each owner now has a vector of coefficients in
$[-B,B]^R\cap\mathbb Z^R$, independent of all current-color
choices.

Use a fixed order within the color. For every vector alternate
the signs of its successive owners, starting with $+1$. Continue
the alternation across all layers and colors, without resetting
it. Although the next vector may depend on earlier choices, all
occurrences of any one vector contribute either zero or one copy
of it to the final sum. There are at most $(2B+1)^R$ vectors.
\end{proof}

\subsection{Encoding parity and expanding adaptive observers}

Use a complete problem $U$ asking whether a deterministic
machine accepts within a specified unary work space bound.
Use a fixed number of tapes, a fixed work alphabet, and an
explicit transition table. A universal simulation with a
configuration counter decides $U$ in linear space in the total
encoding length. The count of work contents is exponential
in the unary bound, and states and head positions add only a
linear number of bits to the counter. Malformed inputs are
rejected. Each polynomial-space decider reduces to this problem
by inserting its code and a polynomial unary bound.

Partition the $2^n$ strings in numeric order into complete
blocks of size $b$ and fewer than $b$ leftovers. At length
$n=2m$ reserve the first $2^m$ complete blocks for the $m$-bit
inputs to $U$, in order. The product of the signs in such a
block must be the sign of $U$ on its index. Prescribe product
$+1$ in every other complete block. Ignore the finitely many
small lengths without room, handling the corresponding instances
of $U$ by a finite table. Thus $b(2m)$ parallel queries suffice
for $U$ at all large $m$. On unreserved complete blocks a
predictor multiplies the other $b-1$ signs. It abstains on
leftovers and reserved blocks. The excluded fraction is at most
$b2^{-n}+b2^{-n/2}$. This proves the positive prediction result
for every signing obeying the products.

Leave the first $b-1$ signs of each block free and express its
last sign by their product times the prescription. Leftovers
are free. A nonempty proper subproduct in a block remains a
nonempty monomial in free signs up to a fixed sign. Indeed if
the last position is used, cancellation leaves the complement
among the first $b-1$ positions. This fact will identify the
resource that a short transcript cannot eliminate.

Take a list for every program of length at most $t$ paired with
every advice string of length at most $t$, so $R\le 2^{2t+2}$.
Use a fixed model with binary work tapes, an $n$-bit query
buffer and read-only input and advice. Truncate work at $n^d$
bits, and use a configuration clock between queries, allowing
enough steps to visit every bounded configuration. A repeat in
such an interval would prevent a new query or halt. Reject an
invalid action by returning zero, in particular a self-query or
an attempt to exceed $b-2$ queries. Cache repeated answers along
a path. These conventions agree with each eligible program for
all sufficiently large lengths, including its allowed advice.

For each target $x$, unfold the computation into a decision tree
with at most $b-2$ distinct queries on a path. At each leaf of
nonzero output $\rho$, form the expression
\[
 \rho A(x)\prod_{(y,\sigma)\ \mathrm{on\ path}}
                  \frac{1+\sigma A(y)}2 .
\]
Use each distinct test once, keeping only paths consistent on
repetitions. Exactly the realized leaf contributes, unless the
output is zero. Summing over targets and multiplying by $2^{b-2}$
gives an integer expansion for the scaled excess of this program
and advice. There are at most $4^b$ terms per target, weights
at most $2^b$ in absolute value, and each term contains its
target and at most $b-2$ other positions.

Substitute the free signs, canceling pairs. Every term still
contains a free variable from the target block, or the target
itself for a leftover. The degree is at most $b^2$. For a term
to be entirely supported on $S$, its target must lie in a block
meeting $S$ or be a leftover in $S$. There are at most $b|S|$
possible targets. Thus Lemma~\ref{p:balance} applies with
\[
 h=b^2,\quad W=2^b,\quad D=Rb4^b.
\]
Eventually $b\le t$, and hence
\[
 \log_2\big(B(2B+1)^R\big)=O(t\,2^{2t})=o(\log_2 g(n)).
\]
This suffices even before undoing the scaling. It remains to
show that a single algorithm can recover the required signing
in the claimed space.

\subsection{Uniform recovery without storing the signing}

\begin{proof}[Completion of the proof of Theorem~\ref{p:cut}]
Give the free variables their $n$-bit position names. List
entries can be regenerated by enumerating a program, advice,
target, path and expansion subset. The simulation sees only
the guessed transcript. It does not ask for any recursively
constructed signs. The only language calculation used by
substitution is $U$ on shorter strings. A shared working area
of $O(n^d)$ bits therefore suffices to regenerate a single
entry, including all tests of validity. It can be released
before any recursive call on that entry.

There are at most $n+2$ layers. To determine whether a named
vertex is active after round $j$, check whether it was active
after round $j-1$ and count its incident terms that were then
fully active, stopping above the cutoff. Check each name in a
term recursively at the smaller round. Thus one needs a stack
of depth $O(n)$, with loop indices and one term per frame.
The conflict neighbors of a vertex can now be regenerated by
scanning terms and using these same tests.

A coloring by names would have too many colors for the next
recursion. Here are details of a deterministic reduction.
Given a proper coloring by strings of length $l$, at each
vertex list for every neighbor the first differing bit
position and the vertex's own bit at that position. Sort the
pairs, remove duplicates and pad with a reserved position to
length $\Delta$. Adjacent vertices get distinct lists. At
their first difference one vertex lists its bit and the other
can never list that bit there. Thus the new length is at most
\[
 \max(1,\Delta)\big(\lceil\log_2(l+2)\rceil+1\big).
\]
For an absolute constant $C$ this halves the length whenever
$l>C(\Delta+1)^2$, by the bound $\log(l+2)=O(\sqrt l)$.
Stop at that threshold. Each color can be regenerated in
$O(\log(n+2))$ rounds of recursion using neighbor scans, with
the peeling calculation called only as a subroutine. In our
parameters
\[
 \Delta=O(t^5 2^{4t}),\qquad C(\Delta+1)^2=o(\log_2 n),
\]
since $2^{8t}\le(\log_2 n)^{4/5}$ eventually. Hence there
are $n^{o(1)}$ colors.

To compute a sign, regenerate the coefficient vector of the
vertex from its owned terms, requesting signs only in strictly
earlier layer and color classes in the processing order. Then
scan all preceding vertices, including those earlier in the
same color in numeric order. Count modulo two those with the
same coefficient vector. Computing their vectors does not
require their signs. Even within the same class the dependencies
of those vectors are strictly earlier classes. Thus the depth
of sign recursion is at most $n^{1+o(1)}$. Per frame the loop
indices, a term, position names, and the $R$ bounded
coefficients need $n^{1+o(1)}$ bits. The peeling and coloring
stacks require at most $n^{2+o(1)}$ additional bits in total,
since they do not call the signing routine. The interpreter
runs only at the bottom of a scan. All space together is
$n^{2+o(1)}+O(n^d)=O(n^d)$.

All scans and recursions terminate, and the indicated orders
are the same regardless of the requested vertex. Reconstruct
a dependent last position by the block rule. This gives a
single deterministic decider for $A$ and completes the proof.
\end{proof}

\subsection{What the threshold measures}

The constraints on complete blocks leave a single parity
equation per block. In a block with product one, the restriction
map to any $b-1$ coordinates is a bijection onto their full
cube. In particular after seeing at most $b-2$ positions other
than a specified target, one can flip the target and a second
unseen position without disturbing the transcript. That local
argument alone says nothing about prediction for one fixed
language. A signing with very regular blocks might be predictable
without queries. The balancing lemma selects one language
simultaneously defeating the indicated collection of observers.
Its induced-subset bound is the reason adaptive access and
unrestricted reuse can coexist with the threshold.

Here is a precise consequence for possible simulations. Fix
the variable choice $b=t$ and the same $g$. For integers $k\ge2$
let $a(k)$ be the infimum of rational $a\ge1$ such that every
deterministic $O(n^k)$-time language has an $O(n^a)$-space
predictor with at most $t-2$ peer queries and at most $t$ advice
bits whose absolute excess exceeds $g(n)$ infinitely often.
Require the bounds on all transcripts. Direct evaluation makes
the set nonempty.

\begin{corollary}
If $\liminf_{k\to\infty}a(k)/k=0$, then
$\mathsf P\ne\mathsf{PSPACE}$.
\end{corollary}

\begin{proof}
If the classes agree, $U$ has an $O(n^c)$-time decider for
a fixed integer $c$. Put $d=\lfloor k/c\rfloor$ for sufficiently
large $k$. The language of Theorem~\ref{p:cut} reduces to $U$
on length $O(n^d)$ by printing its fixed program and a unary
space bound. It therefore has time $O(n^{dc})$. Every exponent
strictly below $d$ fails on this language. Consequently
$a(k)\ge\lfloor k/c\rfloor$ eventually.
\end{proof}

The hypothesis of this corollary is a simulation assertion.
The unconditional theorem separates query budgets for a
specified space range and does not prove that hypothesis.

\section{Recovering the operations before classification}\label{a:stack}

The Boolean theorem used a visible finite library. We now ask
what happens when even the presence of a gate has to be
recovered from a program. Two separate questions arise. Can
one test a proposed run against the schedule, and how much
interaction between memories does the schedule allow?
Bounded context switching is a classical source of decidability
for several stacks \cite{aContext}. The role of the description
of the schedule is important here. Compare also effective
downward closures \cite{aZet}.

Let $S$ be a language of finite words over a specified finite
alphabet of stack names. Write $D(S)$ for all scattered
subwords of words of $S$, allowing arbitrary gaps. An unused
slot has no effect on control. Write $b(S)$ for the supremum
of the numbers of maximal constant runs of letters in its
words, taking zero for the empty language. A finite device
has one initially empty stack per name. A transition pushes,
pops a specified top symbol, tests emptiness or does nothing
on its named stack, and updates the control. A successful
computation ends in a target control with arbitrary stack
contents. Its word of stack names must belong to $D(S)$.
Each transition may also compose a transformation on a fixed
finite data set. Include the final transformation in the
output. These transformations can be stored in finite control,
initially as the identity.

Each transition requires a subset of a finite set of permissions
and incurs a vector of nonnegative integer costs. Combine the
permissions by union and the costs by addition. Order requirements
by inclusion and coordinatewise comparison. For a given output
the frontier consists of the minimal requirements of successful
runs.

\begin{theorem}[Schedule criterion]\label{a:schedule}
For any family of schedule descriptions $e$ on a promise, the
following are equivalent.
\begin{enumerate}
\item Given $e$ and a finite device, it is uniformly decidable
whether a designated output is attainable.
\item All output frontiers with witnessing transition sequences
are uniformly computable.
\item Each $b(S_e)$ is finite and membership in $D(S_e)$ is
uniformly decidable.
\end{enumerate}
For a single fixed language the sole condition is finiteness
of $b(S)$. With unbounded block count the fixed-language
reachability problem is computably enumerable complete.
\end{theorem}

\begin{proof}
A chain of no-op transitions tests any proposed word. For the
empty word use the initial state and no transitions. This
shows the necessity of the membership condition.

If block counts are unbounded, some ordered pair of distinct
letters $i,j$ occurs in adjacent positions arbitrarily many
times in a schedule. Such occurrences cannot overlap. Therefore
$(ij)^m$ is available as a subword for every $m$, and every
word on these two letters is available. Two stacks simulate
a tape with the scanned symbol in control and the two sides
in nearest-first stack order. A move pushes the written letter
on the departing side and pops the other side, using blank
if empty. Private intermediate states force completion of
the instruction. This finite table expansion of a blank-input
machine gives a primitive recursive reduction of halting to
attainment. At any fixed bad description the two letters may
be hardwired.

For fixed $S$ the complement of $D(S)$ has a finite list of
minimal words by Higman's lemma \cite{aHig}. Recall the argument
for a finite alphabet. If there is an infinite sequence with
no earlier word a subword of a later one, choose each next word
of minimum length allowing such a continuation. None is empty.
Infinitely many have the same final letter. Keep the prefix
before the first of those words and follow it by just those
selected words stripped of their last letter. A comparison
within the stripped sequence persists on restoring the letter,
and one from the prefix persists as well. This contradicts
the minimal choice. A finite forbidden list can therefore be
hardwired, proving decidability of membership for fixed $S$.
Enumeration of runs gives the claimed upper bound on attainment.

Assume condition three. Find the first positive $r$ for which
no word of length $r$ with distinct successive letters is in
$D(S_e)$. Selecting one letter from each block or tracing back
a selected word gives $b(S_e)=r-1$. Check the empty run
separately, including whether the empty word belongs to the
downward closure. For each possible nonempty block sequence
within the bound enumerate the control states at all boundaries,
including the accumulated transformations.

Temporarily drop the schedule condition but require positive
length in each block. Record all block lengths, all total costs
and the number of uses of each permission. For each stack build
a one-stack automaton reading transitions annotated by block
indices. It checks its own blocks in order and their prescribed
entry and exit states, retaining its stack across gaps. Finite
control checks positive lengths. The independent runs combine
by interleaving the blocks in the prescribed order. Boundary
states match and other stacks are unchanged during each block.

For precision, the one-stack languages have effective grammars.
Add a bottom symbol and a final draining stage. Use variables
$[p,Z,q]$ for paths removing a top symbol $Z$ between states
$p,q$ without accessing its suffix. Normalize each move at
a specified top to replace it by zero, one or two symbols,
testing the bottom symbol for emptiness. Emit the annotated
move followed by variables for the successive removals of the
replacement symbols in top-first order with intervening states
guessed. Cleanup emits nothing. Decomposing at first returns
gives exactly these productions. The initial variable removes
the bottom symbol into the final state.

Assign nonnegative vector weights to terminals as above. When
an ancestor and proper descendant have the same grammar variable,
replace the ancestor subtree by the descendant subtree.
This preserves derivability, weakly decreases every weight and
strictly decreases tree size. Thus it suffices to enumerate
trees without a variable repeated on any branch, a finite set.
Sum one vector per stack, using zero on unused stacks. Test the
resulting lengths by
\[
 a_1^{\ell_1}\cdots a_m^{\ell_m}\in D(S_e).
\]
Shortening blocks preserves feasibility. Every feasible vector
therefore dominates a feasible vector retained by this procedure.
Convert positive permission counts to membership and minimize.
The grammar trees supply the runs. This proves the second
condition, which implies the first.
\end{proof}

The procedure need not find a schedule containing the witness.
That would require more information about the presentation.
For example, with one stack take all $a^n$ for which a specified
machine has not halted within $n$ steps, using a convention
that includes the empty word. Membership in the downward
closure is uniformly decidable by bounded simulation.
Constructing its finite automaton uniformly would decide
nonhalting by testing infinitude. Thus frontier computation
can succeed without effective automaton extraction.

\subsection{An unconditional change of complexity class}

Assume for the following fixed schedule that subword coverage
is polynomial-time decidable. This is automatic nonuniformly
for a fixed language, by the finite list proof. For a device
$M$ and target, define a language of finite descriptions of
games. Each game stores an explicit string of state bits with
two distinguished bits indicating whether the goal has been
reached and whose turn it is. A player chooses one of two moves.
For each move a circuit computes the next state. Every gate
is a NAND annotated by a transition sequence. It computes
NAND exactly when that sequence is a successful run of $M$,
and returns zero otherwise. A gate input can read a state bit,
a constant or an earlier gate. Each next bit must be a constant,
a copy of itself or a gate output. An initial state is supplied.
The seeker must reach the goal in finite time against all play.

\begin{theorem}\label{a:game}
For fixed $M$ the game problem is in $\mathsf P$ if the target
is unattainable and $\mathsf{EXPTIME}$-complete otherwise.
For a fixed schedule, deciding from the device whether the game
problem belongs to $\mathsf P$ is decidable exactly for bounded
block count. In the unbounded case it is co-computably enumerable
complete.
\end{theorem}

\begin{proof}
With no successful annotation all gates vanish. The two observed
bits then evolve autonomously for each move. Solve the resulting
four-state game. In general, check annotations by direct simulation
and enumerate the exponential state space. Start from goal states
and repeatedly add seeker states with some successor already
included and opponent states with both successors included.
Induction on first entry gives a finite winning bound, and
outside the final set the opponent can avoid the goal forever.

A single successful annotation can be fixed and reused at every
gate. NAND implements arbitrary polynomial-size Boolean circuits
with linear overhead for a fixed basis. In particular a
polynomial-space alternating decider has configurations encodable
by polynomially many bits, a control test for existential or
universal states and two polynomial-size successor circuits.
Duplicate deterministic choices, make rejection an absorbing
nongoal and set the goal on acceptance. Identity outputs can
be buffered by two negations. The resulting game expresses
acceptance. Alternating polynomial space equals deterministic
exponential time \cite{mCKS}. The deterministic time hierarchy
gives $\mathsf P\subsetneq\mathsf{EXPTIME}$ \cite{aAB}, so
membership in $\mathsf P$ detects precisely nonattainment.
Apply Theorem~\ref{a:schedule}.
\end{proof}

The bit-copy restriction is used in the four-state argument.
More generally, for a single fixed effective presentation of
a schedule family, uniform classification by this test can be
obtained whenever the coverage checks used for the individual
games exist and the two conditions in part three of
Theorem~\ref{a:schedule} hold. The classifier computes
attainment. It has no need to output the individual game solvers.

\section{When does one algorithm classify a whole region?}\label{a:meta}

We now turn the problem of finding an algorithm into the decision
problem to be classified. A finite upper limit on a resource and
a uniform algorithm across all finite limits can be radically
different requirements. We give an exact description of the
possible failures of uniformity. We state the result for general
families of regions to separate the role of the order from that
of the underlying machine.

\subsection{Regions distinguishable by finite tests}

Let $Q$ be a nonempty computable space of finite parameters,
encoded by natural numbers. Let $B_i\subseteq Q$ be a computable
sequence of nonempty regions. Require uniformly decidable
membership and inclusion. Suppose that for each $i$ and each
finite list of regions none of which contains $B_i$, there is
a point of $B_i$ outside their union.

For example take $Q=\mathbb N^d$ and
\[
 B(a)=\{q:q\le a\},\qquad
 a\in(\mathbb N\cup\{\infty\})^d
\]
with coordinate order. Use the finite coordinates of $a$ and
replace infinite coordinates by a sufficiently large integer.
This avoids all the indicated regions. More generally, every
family of nonempty downward closed directed sets has the
property. For each noncontainment choose a witnessing point
inside the given set and take a common upper bound there.
For finite words ordered by scattered subword, one example is
the family of concatenations
\[
 A_0^*\,\{\epsilon,c_1\}\,A_1^*
       \cdots\{\epsilon,c_l\}\,A_l^*
\]
over a fixed alphabet with subalphabets $A_j$. Each factor is
directed, by concatenation in a star and by choosing the letter
in an optional factor. Factorwise upper bounds suffice.
Automata decide membership and inclusion, using emptiness of
the product with a complemented automaton.

Fix $n\ge1$ and a predicate $A$ complete for $\Sigma^0_n$
under primitive recursive many-one reductions. Presentations
are primitive recursive maps $g_e(q,x)$ to instances of $A$,
with $x$ an additional arbitrary natural number. Use an ordinary
syntactic enumeration of primitive recursive definitions with
total computable evaluation and primitive recursive insertion
of constants. A presentation succeeds on $B_i$ if one ordinary
algorithm decides $A(g_e(q,x))$ there for all $x$. We may extend
it by rejection outside the region. Write $F_e$ for the set of
failed regions. Algorithms for different regions need not be
uniform in the index of the region.

\begin{theorem}[Simultaneous classification]\label{a:regions}
The families of failure sets obtained by primitive recursive
choices of presentation from a parameter are precisely the
uniformly $\Pi^0_{n+2}$ upward families on these regions.
One can realize each family so that on every successful region
all but finitely many pairs give yes, whereas on every failed
region the restricted yes set has the full Turing degree of
$A$. The reduction from $A$ to such a restricted set is uniform
given the region. For a $\Pi^0_n$-complete base reverse the
polarity of the answers inside the regions.
\end{theorem}

This strengthens the single-index question about recursive
enumerable sets by coordinating the answers on overlapping
regions. We use Post's theorem and the ordinary arithmetical
hierarchy \cite{aMarks}. In particular, with
$O=\emptyset^{(n-1)}$, the sets enumerable in $O$ are exactly
the $\Sigma^0_n$ sets, uniformly.

\begin{proof}
Success persists under restriction. Guess an ordinary program,
require it to be total and binary valued, and require its
accepting set to equal the indicated restricted set.
Totality with binary output is $\Pi^0_2$. Inequality of the
sets is witnessed by a disagreement on one input and is
$\Sigma^0_{n+1}$, by combining the two directions of
disagreement. Thus success belongs to $\Sigma^0_{n+2}$.

Conversely fix the desired upward failure family $F$, suppressing
its external parameter. By the normal form relative to $O$ write
\[
 i\notin F\quad\Longleftrightarrow\quad
 \exists w\,\forall u\,\exists v\ R(i,w,u,v)
\]
with $R$ decidable in $O$. Let $\ell_s(i,w)$ be the greatest
$k\le s$ for which all $u<k$ have witnesses $v\le s$.
These lengths are nondecreasing and are unbounded exactly for
true witnesses $w$.

Choose $q(i,r)\in B_i$ avoiding every $B_j$ with $j\le r$
and $B_i\not\subseteq B_j$. This is an effective search by the
hypotheses. Thus for fixed $j$ a point assigned to a region
not contained in $B_j$ can enter $B_j$ only with $r<j$.
This uniform bound, including when $i$ varies, is the feature
needed for simultaneous coding.

We enumerate one set $V$ of triples $(q,r,y)$ relative to $O$,
using $x=\langle r,y\rangle$. In every row $(q,r,\cdot)$
enumerate all $y>r$ and every $y=z+1$ with $A(z)$ true.
Thus if no further action is taken the row omits zero and
records the first $r$ bits of $A$. Additional actions fill
whole rows. All instructions to enumerate infinite sets are
dovetailed.

At stage $t$ introduce a marker $(i,t)$ for each $i\le t$.
A placement uses a new number $r$ greater than the current
stage and every previously assigned number. Reserve the row
$(q(i,r),r,\cdot)$ and fill all other rows with that number.
At the end of each stage $s$ fill all rows of numbers at most
$s$ that have never been assigned. At a stage $s>t$ move
$(i,t)$ if one of the following lengths increased since the
preceding stage:
\[
 \ell_s(j,w),\qquad j\le i,\quad B_i\subseteq B_j,\quad w\le t.
\]
A move fills the reserved row and makes a fresh placement.
There are only finitely many actions to initiate at each stage.
The only partially filled rows in the limit are the final
placements of markers moving finitely often.

If $i\in F$, all monitored regions containing $B_i$ fail.
For fixed $t\ge i$ every monitored length is bounded. Thus
the marker settles in $B_i$ with $r\ge t$. Given $z$, search
with the restricted oracle for a row inside $B_i$ with
$r>z$ omitting zero. Read its answer at $z+1$. This computes
$A(z)$ uniformly. The converse Turing reduction follows from
membership in $\Sigma^0_n$.

If $j\notin F$, choose a true witness $w$ for $j$. Placements
from regions not contained in $B_j$ contribute at most $j$
partial rows there, since row numbers are never reused.
For $B_i\subseteq B_j$ with $i\ge j$ and $t\ge w$ the marker
moves infinitely often by monitoring $(j,w)$. Only finitely
many labels have $t<w$. For each of the finitely many $i<j$
with $B_i\subseteq B_j$, success holds at $i$ by downward
closure. Its own true witness moves all markers for that $i$
with sufficiently large $t$ infinitely often. This leaves
finitely many partial rows, each with finitely many omissions.

The set including the suppressed parameter is $\Sigma^0_n$.
Apply one primitive recursive reduction to $A$ and insert the
parameter to get the promised presentations. The oracle was
used to establish definability of the set. The resulting
description maps are primitive recursive. Complementation
inside a decidable region proves the last assertion.
\end{proof}

\subsection{Why the finite avoidance hypothesis is exact}

\begin{corollary}\label{a:avoid}
For a uniformly decidable family of nonempty regions with
decidable inclusions, realization of all upward failure sets
of the stated complexity is equivalent to the finite avoidance
hypothesis of Theorem~\ref{a:regions}.
\end{corollary}

\begin{proof}
If $B_i$ is covered by finitely many $B_j$ none of which
contains it, prescribe failure exactly on the regions containing
$B_i$. This is an upward decidable family. Each covering region
would have a decider. Testing membership and applying the first
available decider would give one on $B_i$, a contradiction.
The converse is Theorem~\ref{a:regions}.
\end{proof}

For example the region consisting of two incomparable individual
permission sets can be classified by separate programs for the
two sets. Requiring a common program on their union adds no
obstruction. By contrast an infinite directed family can carry
an obstruction absent at each of its finite stages. The
distinction is detected by finite covers, even though the
algorithms in question may take arbitrarily long.

\subsection{Exact index costs on boxes}

For the boxes above, fix $d\ge1$. Let $P(A)$ test success at a
specified cut $a$, and $U(A)$ test whether for every finite cut
there exists a classifier, potentially different at each cut.

\begin{theorem}\label{a:jumps}
For either polarity of the base predicate the following hold.
\begin{enumerate}
\item $P(A)$ is $\Sigma^0_{n+2}$-complete even at one fixed cut.
\item $U(A)$ is $\Pi^0_{n+3}$-complete even for $d=1$.
\item The function listing the minimal failed cuts has Turing
degree $\emptyset^{(n+3)}$, even in dimension one and also
when only minimal finite failures are requested.
\end{enumerate}
Lists are in a fixed computable order. Predicate reductions
are primitive recursive many-one reductions.
\end{theorem}

\begin{proof}
The upper tests follow from the success formula and one further
universal number quantifier. For the first lower bound prescribe
failure everywhere or nowhere by a $\Pi^0_{n+2}$ condition on
the index. For the second take any $\Sigma^0_{n+3}$ predicate
$\exists k\,Q(e,k)$ with $Q$ in $\Pi^0_{n+2}$. Prescribe
\[
 a\in F_e \iff
 a_1=\infty\ \lor\
 \big(a_1<\infty\ \land\ \exists k\le a_1\ Q(e,k)\big).
\]
This upward predicate has the requisite complexity by bounded
quantification. A finite failure exists exactly for the given
existential predicate. Apply Theorem~\ref{a:regions}. Reading
the list also decides the existential predicate.

Every infinite sequence of cuts has an infinite nondecreasing
subsequence, by passing to such a subsequence one coordinate at
a time. In one coordinate either a value recurs infinitely or
the finite values admit an infinite strictly increasing
subsequence. Thus no infinite antichain or infinite strict
descent exists, and every upward set has a finite basis. For
a proposed finite antichain require failure at each member and
no failure outside its upward closure. Existence of an outside
failure is $\Sigma^0_{n+3}$. The stated jump therefore suffices
to search all candidates. The same proof works on finite cuts.
\end{proof}

Starting afresh with presentations over the preceding predicate
at each step, any nonempty word of $p$ operations $P$ and $u$
operations $U$ gives completeness at level $n+2p+3u$, with
existential polarity for a final $P$ and universal polarity for
a final $U$. This follows by induction. In particular a single
algorithm on the top box has a lower index complexity than
allowing separate algorithms at all finite boxes.

If the minimal failures in three dimensions are
$(\infty,\infty,0)$ and $(0,5,\infty)$, every finite box
succeeds. Capping just the second coordinate at four restores
success from the top. In general setting a selection of
coordinates to zero restores success precisely if the selection
hits the positive supports of all minimal failures below the
current cut. A failure at the origin cannot be removed this way.
These assertions follow by testing each basis element for
containment after deletion. The same hitting-set calculation
used for finite machines applies here even when finding its input
requires an arithmetic jump.

\section{Realizing a complexity diagram by one integral machine}\label{a:bridge}

We finish by joining three constructions. A machine has a minimum
state dimension at each prime. A question about strategies has
a complexity determined by its permitted observations. A costed
program may in turn decide which preparations of the machine
are possible. We specify exactly how the interfaces are joined,
so that one can prove an inverse theorem about their combination.

\subsection{The order on the answers}

Form a set $\mathcal T$ of structural answers as follows.
Start with the finite alternating words in the two quantifiers,
including the empty word. Order words by subsequence. Use as
an answer any nonempty finite downward closed set of these words.
Place two further answers $\mathrm{Space}<\mathrm{Exp}$ above
all the finite sets. The finite sets are ordered by inclusion.
The two higher answers mean the second and first cases of
Theorem~\ref{v:spectrum}, respectively. At a finite answer use
the tagged prefix problem of its maximal words.

Every alternating word of length $k$ contains both alternating
words of length $k-1$ when $k\ge2$. Thus the maximal words
have a common length and there are at most two. The union of
two finite answers is again an answer. More generally the join
of a finite nonempty list is its largest higher answer, if
present, and otherwise its union. We use the singleton containing
the empty word as the bottom element.

\begin{lemma}\label{a:union}
For coordinate views, and separately for linear views over any
fixed finite field, the following hold.
\begin{enumerate}
\item Passing to a larger hereditary family can only increase
the structural answer.
\item The answer of a finite union of hereditary families is
the join of the answers.
\item Every answer is realized by taking the hereditary closure
of a finite list of templates, each used at all sizes.
\end{enumerate}
\end{lemma}

\begin{proof}
For a given template the sizes present in each family form
an initial segment. A finite union of bounded initial segments
is bounded. Consequently every template occurring in the
union occurs already in one constituent. This proves the
first two assertions using Theorems~\ref{v:spectrum}
and~\ref{l:linear}. In a finite answer the available words
are downward closed by deleting whole blocks.

For $\mathrm{Exp}$ use the disjoint triple and for
$\mathrm{Space}$ the staircase. In the latter case the views
are nested, a condition preserved even by restriction to
arbitrary linear subspaces. No first-case template occurs,
as each has incomparable views at some size.

For a single word $w$ use its prefix template. All views remain
nested. The number of distinct view levels is bounded by the
number of existential blocks, excluding an unbounded staircase.
We verify that the available words are exactly the subsequences
of $w$. One inclusion follows by deletion. For the other, take
an occurrence of another word at size one. After restrictions,
the original universal blocks still generate a filtration of
the observed subspaces by accumulated span. Its last term,
including unseen final columns if present, is the whole dual
space, because restriction to a subspace is onto on duals.
For coordinate deletions the same statement holds with
coordinate spans.

Select the original existential blocks that supplied the retained
rows. Distinct successive existential letters of the new word
require a strict increase in dimension, so they come from
strictly ordered original blocks. Between them there must be
an original universal block. If the new word starts with a
universal before a retained row, that first view has positive
dimension and requires an earlier universal. If the word ends
with a universal after a row, the last view misses a dimension
and requires a later universal. For a single universal or
existential the claim follows from nonzero dimension or a
retained row, respectively. These choices exhibit the desired
subsequence. Taking the union for maximal words proves the
third assertion, including the empty template.
\end{proof}

The finiteness in the second assertion is essential. The union
of all submatrix closures of individual finite staircases has
the space answer although every individual closure has bottom
answer. Thus a finite deletion rule and a limit of such rules
can give different predictions.

\subsection{Prime observations as permissions}

A fixed interface assigns a template to each of finitely many
distinct primes. At inventory $S$ run a single integral machine
with the preparations allowed by $S$. Permit the template at
$p$ if some experiment is nonzero modulo $p$. Take the union
of the hereditary closures of all permitted templates, always
including the empty matrix. An instance of the resulting
problem gives the observation matrix and verifier under the
promise of belonging to that family. No tag naming a prime
or a witnessing experiment is required.

\begin{theorem}[Simultaneous realization by prime tests]\label{a:prime}
Let $E$ be a finite set of resources. The maps
\[
       2^E\longrightarrow\mathcal T
\]
obtained by the preceding interface are exactly the isotone
maps. Every such map can be realized with a single integer
coordinate, addition, a single identity readout and finitely
many integer preparations with permission requirements.
The same preparations give the same diagram for coordinate
views and for linear views over every fixed finite field.
For an explicitly specified diagram the construction and
recovery of all minimal removals are effective.
\end{theorem}

\begin{proof}
Increasing permissions preserves any witnessing experiment.
Apply Lemma~\ref{a:union}. Conversely let $f$ be isotone.
For each inventory $S$ take the finite template list realizing
$f(S)$ in the lemma, omitting the empty template. Pool the
lists, using one prime per distinct template. For each template
take as its activation set the upward closure of the inventories
where it was listed. At $T$ the answer is therefore
\[
                 \bigvee_{S\subseteq T} f(S)=f(T).
\]
The term $S=T$ supplies equality. No term from a smaller
inventory can increase the answer beyond $f(T)$.

For an explicit realization let $c_S$ be the product of the
primes inactive at $S$, with empty product one. Make $c_S$
available as a preparation requiring exactly $S$. At $T$ the
preparation $c_T$ is available and divides all enabled
preparations. A prime is active if and only if this integer is
nonzero modulo that prime. Addition cannot change universal
divisibility. This is the one-dimensional case of
Corollary~\ref{m:frontiers}. The characterizing primes refer to
the integral machine, independently of the field of the
observed input.

For any upward target set of answers, pull it back along $f$.
The minimal elements of the preimage below the current inventory
are the minimal supports. Hit all of them to disable the target,
as in Theorem~\ref{m:removal}. Enumeration over $2^E$ is a finite
algorithm without any polynomial running-time assertion.
\end{proof}

\begin{example}[Two independent changes of observation]\label{a:example}
Take permissions $a,b$ and the following preparations.
\[
\begin{array}{c|rrrr}
\text{requirement}&\varnothing&\{a\}&\{b\}&\{a,b\}\\ \hline
\text{integer}&30&15&10&1
\end{array}
\]
Prime two permits the all-zero rectangular prefix
$\exists\forall$. Prime three permits the all-one prefix
$\forall\exists$. Prime five permits the equal three-sided
triangle of Theorem~\ref{v:triangle}, which gives the exponential
answer by the extra-column test. The structural answers are
\[
\begin{array}{c|l}
 \varnothing&\text{polynomial time}\\
 \{a\}&\Sigma_2^{\mathsf P}\text{-complete}\\
 \{b\}&\Pi_2^{\mathsf P}\text{-complete}\\
 \{a,b\}&\mathsf{NEXP}\text{-complete}.
\end{array}
\]
At the top inventory the lower bound works with a CNF verifier
in the coordinate model. With the triangle disabled but both
rectangles retained the answer would be their tagged union.
This can be accomplished by replacing the final preparation
by five. The integral dimension is one throughout both examples.
Distinguishing the two diagrams requires the modular observations.
\end{example}

The theorem is a representation with an explicit rule connecting
observations to permissions. Knowing the minimum dimension of a
machine in isolation does not identify a verifier. For instance
interchanging the templates assigned to two primes can change
the answer at a single permission without changing any machine
experiment. Conversely, the same observation family may be
implemented by many different machines.

\subsection{Costed programs and classification of the composite}

Replace the freely chosen inventory by a finite device of
Theorem~\ref{a:schedule}. A designated output licenses a specified
preparation when some run attains it within the permission and
cost limits. Different preparations can use separate runs under
the same limits. A single sum of costs over all preparations
would be a different convention. Restrict here to the integer
preparations, addition and identity readout above.

\begin{corollary}\label{a:combined}
For a family of schedules the entire structural diagram of
these composite problems, represented by the minimal requirements
for each upward target, is uniformly computable exactly under
condition three of Theorem~\ref{a:schedule}. Necessity already
holds for one prime controlling one nonempty template.
\end{corollary}

\begin{proof}
Compute the frontier for each licensable output. A prime is
active exactly when one enabled preparation is nonzero there.
Take the minimized union of its witnessing requirements.
For any set of primes required together take the union of
permissions and the coordinatewise maximum of costs, over all
choices of one witness per prime, then minimize. This operation
is exact because independent runs may reuse the budget. There
are finitely many prime sets. Their joins determine which ones
suffice, and another minimized union gives the requested frontier.
Unbounded coordinates cause no extra cases because every
individual successful run is finite.

Conversely let an arbitrary designated output enable the
preparation one, keeping two freely available. Use prime two
for the staircase. Reaching the space answer at some cost is
equivalent to attaining the output. A frontier algorithm
decides the latter by nonemptiness. Apply the schedule criterion.
\end{proof}

\begin{corollary}[Classifying a classifier for games]\label{a:real}
There is a fixed two-stack schedule and a primitive recursive
syntax for families of games such that deciding whether
membership in $\mathsf P$ is uniformly decidable on a given
box is $\Sigma^0_3$-complete. Deciding whether it is decidable
separately on every finite box is $\Pi^0_4$-complete.
The minimal failure list has degree $\emptyset^{(4)}$.
More generally all the upward $\Pi^0_3$ failure families of
Theorem~\ref{a:regions} occur for this same classification
question.
\end{corollary}

\begin{proof}
Use $(ij)^*$ with skipped slots. The base descriptions are
finite devices with a designated target. The test asks whether
the associated language of games in Theorem~\ref{a:game}
belongs to $\mathsf P$. It is $\Pi^0_1$-complete by that
theorem and the primitive recursive simulation of a tape by
two stacks. Use primitive recursive maps to these device
descriptions, with an invalid code interpreted as a fixed
device having no accepting run. Theorems~\ref{a:regions}
and~\ref{a:jumps} apply with $n=1$ and reversed polarity.
\end{proof}

For instance the failure set consisting solely of the infinite
cut in one dimension can be realized with all but finitely many
answers on each finite box on the hard side of the game
dichotomy. Each finite box therefore admits a finite exception
table. No single effective procedure can supply such tables
for all finite cuts of that presentation, since on input
$(q,x)$ it would suffice to request the table at $q$.
This conclusion concerns a question about actual membership
in a complexity class. It does not rely on different names
for classes whose separation is unknown.

\section{Scope of the representation}\label{a:scope}

Three different types of equality have entered the proofs.
The parsimonious reduction preserves every solution count.
The machine quotient preserves the answer in every surrounding
experiment. The realization by primes preserves an ordered list
of structural outcomes. One can move from the first comparison
to a decision reduction by testing positivity. One cannot infer
a solution bijection from agreement of phase diagrams. In
particular the counting assertion in Theorem~\ref{v:triangle}
needed a separate argument even after the hereditary
classification was known.

The hypothesis on legal restrictions is equally consequential.
Consider the triangle with one of its address groups held to a
single bit. It still contains the extra-column configuration
of \eqref{v:five} at every size. Removing that bit altogether
leaves $(X,Y,XY)$. For this latter family the two independent
rows give the space lower bound. The third row sees both
addresses and can be eliminated by disjoining its two possible
values at the verifier. For any fixed first two functions a
successful third function exists exactly when each pair admits
one of the two answers, since its arguments are the whole
pair. Proposition~\ref{v:pair} for the remaining two rows
gives the space upper bound. Thus a single change of visibility
has a specific logical effect. It forces one answer to persist
across two settings of an unobserved selector.

In the graph model the decisive distinction between infinitely
many finite components and one infinite component is the ability
to transmit mutually extending prefixes. In the peer model the
last query removes an undetermined coordinate of a parity
constraint. In the integral model a prime sees whether a whole
reachable module is killed by reduction. Each conclusion uses
a constructive argument for the available operation and an
upper bound valid after its removal. This combination is the
sense in which an internal operation explains a boundary here.

Finally, none of the representation statements supplies a
canonical presentation for an arbitrary language. The schedule
theorem says exactly what information is enough in one model.
The simultaneous classification theorem then shows how broad
the range of outcomes can already be within a single syntax.
The useful question for a new application is which experiments
and restrictions its description actually supports, and whether
the proposed translation preserves their resource costs.

\section*{Disclosure}
AI systems assisted with proof development, literature review, drafting and consistency checks. The text was primarily generated with AI assistance. The proofs have been reviewed informally and have not been formally verified.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\bibitem{vCheng}
C. Cheng, L.-H. Fung, J.-H. R. Jiang, F. Slivovsky and T. Tan.
\href{https://doi.org/10.4230/LIPIcs.SAT.2025.10}{Fine-Grained Complexity Analysis of Dependency Quantified Boolean Formulas}.
SAT 2025, LIPIcs 341, article 10.

\bibitem{vFung}
L.-H. Fung, C. Cheng, J.-H. R. Jiang, F. Slivovsky and T. Tan.
\href{https://arxiv.org/abs/2511.07337}{Model Counting for Dependency Quantified Boolean Formulas}.
arXiv:2511.07337.

\bibitem{lGH}
W. Gasarch and J. Hirst.
\href{https://arxiv.org/abs/math/9404206}{Reverse mathematics and recursive graph theory}.
arXiv:math/9404206.

\bibitem{lHarel}
D. Harel.
\href{https://doi.org/10.1016/S0304-0208(08)73075-5}{Recurring dominoes: Making the highly undecidable highly understandable}.
North-Holland Mathematics Studies 102 (1985), 51--71.

\bibitem{lHjorth}
G. Hjorth.
\href{https://logic.ucla.edu/greg/vienna.pdf}{Vienna notes on effective descriptive set theory and admissible sets}.
Lecture notes, 2010.

\bibitem{mFK}
M. L. Fredman and L. Khachiyan.
\href{https://doi.org/10.1006/jagm.1996.0062}{On the complexity of dualization of monotone disjunctive normal forms}.
Journal of Algorithms 21 (1996).

\bibitem{mTATA}
H. Comon et al.
\href{https://www.eecs.harvard.edu/~shieber/Projects/Transducers/Papers/comon-tata.pdf}{Tree Automata Techniques and Applications}.

\bibitem{mGupta}
A. Gupta.
\href{https://www2.eecs.berkeley.edu/Pubs/TechRpts/1992/Archive/ERL-92-83.pdf}{The flow-table technique for the synthesis of asynchronous sequential circuits}.
UCB/ERL M92/83, University of California, Berkeley, 1992.

\bibitem{mGJS}
M. R. Garey, D. S. Johnson and L. Stockmeyer.
\href{https://www.sciencedirect.com/science/article/pii/0304397576900591}{Some simplified NP-complete graph problems}.
Theoretical Computer Science 1 (1976).

\bibitem{mCKS}
A. K. Chandra, D. C. Kozen and L. J. Stockmeyer.
\href{https://research.ibm.com/publications/alternation}{Alternation}.
Journal of the ACM 28 (1981).

\bibitem{mVeanes}
M. Veanes.
\href{https://www.microsoft.com/en-us/research/publication/on-computational-complexity-of-basic-decision-problems-of-finite-tree-automata/}{On computational complexity of basic decision problems of finite tree automata}.
1997.

\bibitem{mKMW}
S. Kiefer, I. Maru\v{s}i\'c and J. Worrell.
\href{https://lmcs.episciences.org/3224}{Minimisation of multiplicity tree automata}.
Logical Methods in Computer Science 13 (2017).

\bibitem{mStanley}
R. P. Stanley.
\href{https://arxiv.org/abs/1602.00166}{Smith normal form in combinatorics}.
arXiv:1602.00166.

\bibitem{aAB}
S. Arora and B. Barak.
\emph{Computational Complexity: A Modern Approach}.
Cambridge University Press, 2009.

\bibitem{aAuto}
H. Buhrman, L. Fortnow, D. van Melkebeek and L. Torenvliet.
\href{https://arxiv.org/abs/math/9807185}{Separating complexity classes using autoreducibility}.
arXiv:math/9807185.

\bibitem{aContext}
S. La Torre, P. Madhusudan and G. Parlato.
\href{https://doi.org/10.1007/978-3-642-12200-2_10}{The language theory of bounded context-switching}.
LATIN 2010.

\bibitem{aHig}
G. Higman.
\href{https://doi.org/10.1112/plms/s3-2.1.326}{Ordering by divisibility in abstract algebras}.
Proceedings of the London Mathematical Society (1952).

\bibitem{aLeaf}
T. Peichl and H. Vollmer.
\href{https://dmtcs.episciences.org/287}{Finite automata with generalized acceptance criteria}.
Discrete Mathematics and Theoretical Computer Science.

\bibitem{aMarks}
A. Marks.
\href{https://math.berkeley.edu/~marks/notes/computability_notes_v1.pdf}{Computability theory}.
Lecture notes.

\bibitem{aPost}
E. L. Post.
\href{https://www.jstor.org/stable/j.ctt1bgzb1r}{The Two-Valued Iterative Systems of Mathematical Logic}.
Princeton University Press, 1941.

\bibitem{aZet}
G. Zetzsche.
\href{https://arxiv.org/abs/1503.01068}{An approach to computing downward closures}.
arXiv:1503.01068.

\bibitem{aGames}
G. Peterson, J. Reif and S. Azhar.
\href{https://doi.org/10.1016/S0898-1221(00)00333-3}{Lower bounds for multiplayer noncooperative games of incomplete information}.
Computers and Mathematics with Applications (2001).

\bibitem{aScholl}
C. Scholl, J.-H. R. Jiang, R. Wimmer and A. Ge-Ernst.
\href{https://ojs.aaai.org/index.php/AAAI/article/view/3973}{A PSPACE subclass of dependency quantified Boolean formulas and its effective solving}.
AAAI 2019.

\bibitem{aTwo}
B. Aspvall, M. F. Plass and R. E. Tarjan.
\href{https://doi.org/10.1016/0020-0190(79)90002-4}{A linear-time algorithm for testing the truth of certain quantified Boolean formulas}.
Information Processing Letters (1979).

\bibitem{aSav}
W. J. Savitch.
\href{https://doi.org/10.1016/S0022-0000(70)80006-X}{Relationships between nondeterministic and deterministic tape complexities}.
Journal of Computer and System Sciences (1970).

\end{thebibliography}
\end{document}